\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,textwidth=400pt,textheight=630pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{listings}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\lcs}{\operatorname{lcs}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\pre}[2]{#1_{1:#2}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\mv}[1]{\textsf{#1}}
\newcommand{\ctz}{\operatorname{ctz}}
\newcommand{\doi}[1]{doi:\,\href{https://doi.org/#1}{\nolinkurl{#1}}}
\lstdefinelanguage{lean}{
  keywords={theorem,def,structure,where,fun,let,if,then,else,by,match,with},
  sensitive=true, comment=[l]{--}, string=[b]"}
\title{Certified lower bounds above \texorpdfstring{$0.8$}{0.8}\texorpdfstring{\\}{ }for the
Chv\'atal--Sankoff constant\texorpdfstring{\\}{ }via a symmetric dynamic-programming automaton}
\author{Zachary Frazier\thanks{Independent Researcher, Seattle, WA, USA. ORCID:
\href{https://orcid.org/0009-0007-7212-9769}{0009-0007-7212-9769}.}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
The Chv\'atal--Sankoff constant $\gamma$ is the limit of $\E[L_n]/n$, where $L_n$ is the
length of a longest common subsequence of two independent, uniformly random binary strings
of length $n$. Its value is unknown, and proved lower bounds have improved only slowly since
1975. We introduce the \emph{balanced corner automaton}, a finite-state machine that reads
the two strings one letter at a time and remembers only an L-shaped strip along the right
and bottom edges of the longest-common-subsequence dynamic-programming table. The
construction treats the two strings symmetrically and has no tuning parameter other than
the width of the strip. A lower bound on $\gamma$ is certified by an integer potential on
the states that satisfies one linear inequality per state. We prove that such certificates
are sound, that the bounds they give converge to $\gamma$ as the strip widens, and that
only states whose two arms have equal height need to be stored. The result is
$\gamma>0.8001$, which crosses $0.8$ and improves the previous record of $0.7927$. Its
certificate has about six billion states, was computed on a single workstation, and is
checked in exact integer arithmetic by an independent verifier. The soundness proofs are
formalized in Lean~4 using only its core library, and a smaller certificate, giving
$\gamma>0.7942$, is checked inside the Lean kernel. The same construction for alphabets of
three and four letters improves the best known lower bounds to $\gamma_3>0.6955$ and
$\gamma_4>0.6256$.
\end{abstract}

\section{Introduction}\label{sec:intro}

For finite binary words $u,v\in\bits^*$, let $\lcs(u,v)$ be the length of a longest common
subsequence of $u$ and $v$. Let $X=X_1X_2\cdots$ and $Y=Y_1Y_2\cdots$ be independent
sequences of independent uniform bits, and write $\pre{X}{i}=X_1\cdots X_i$. Chv\'atal and
Sankoff~\cite{ChvatalSankoff1975} showed by superadditivity and Fekete's lemma that
$L_n=\lcs(\pre{X}{n},\pre{Y}{n})$ satisfies
\[
  \gamma:=\lim_{n\to\infty}\frac{\E[L_n]}{n}=\sup_{n\ge1}\frac{\E[L_n]}{n}.
\]
The exact value of $\gamma$ remains open. Simulations place it near
$0.8122$~\cite{Dancik1994,BoutetDeMonvel1999,BukhCox2022}, while rigorous lower and upper
bounds have narrowed slowly over five decades (\cref{tab:history}).

\begin{table}[t]\centering\footnotesize
\begin{tabular}{@{}lllll@{}}\toprule
Year & Authors & Lower bound & Upper bound & Verification\\\midrule
1975 & Chv\'atal and Sankoff~\cite{ChvatalSankoff1975} & 0.727272 & 0.866595 & analytic\\
1979 & Deken~\cite{Deken1979} & 0.7615 & & Markov chain\\
1995 & Dan\v{c}\'ik and Paterson~\cite{Dancik1994,DancikPaterson1995} & 0.773911 & 0.837623 & Markov chain / spectral\\
2009 & Lueker~\cite{Lueker2009} & 0.788071 & 0.826280 & interval / fixed-point\\
2024 & Heineman et al.~\cite{Heineman2024} & 0.792665992 & & window-pair solver\\
2026 & Tomar~\cite{Tomar2026} & & 0.821963 & Lean~4 (Mathlib)\\
\midrule
     & this paper (\cref{thm:main-kernel}) & 0.794282793 & & Lean~4 kernel (core + limit)\\
     & this paper (\cref{thm:main-checker}) & 0.800198854 & & standalone C++17 verifier\\\bottomrule
\end{tabular}
\caption{Proved bounds on the binary Chv\'atal--Sankoff constant $\gamma$. Our rates are
truncated, not rounded.}\label{tab:history}
\end{table}

\subsection*{From window pairs to dynamic-programming frontiers}
The previous record lower bounds, due to Lueker~\cite{Lueker2009} and to Heineman et
al.~\cite{Heineman2024}, come from a controlled Markov chain on pairs of look-ahead windows
$(A,B)\in\bits^\ell\times\bits^\ell$. When the first letters of the two windows match, both
are consumed for a reward of $1$. When they differ, the first letter of either $A$ or $B$
must be discarded, and the shortened window is refilled with a fresh random bit. A discarded
letter is forgotten, so the automaton has to commit early to a single alignment, and its raw
state space grows as $4^\ell$: the bound $0.7927$ of~\cite{Heineman2024} needed
$\ell=21$, that is, $4^{21}$ raw window pairs.

One can do much better by keeping dynamic-programming information about the window instead
of discarding letters. A natural first step---tracking one capped row of the LCS table along
a window of $Y$---already needs orders of magnitude fewer states than window pairs. But it
is awkward in three ways: it treats $X$ and $Y$ differently, which costs a factor of two in
symmetry reduction; the row height has to be capped at a tuning parameter $c_{\max}$; and it
needs three moves of unequal weights ($1$, $1$, and $2$).

The \emph{balanced corner automaton} introduced here avoids all three. Its only parameter is
an integer $w\ge1$, and we call $W=2w$ its width. A state $(x,y,d^v,d^h)\in\bits^{4w}$
holds the last $w$ letters read from each of $X$ and $Y$, together with two binary vectors
$d^v,d^h\in\bits^w$. These describe two staircases of $0/1$ steps that lie at or below the
LCS table along the last $w$ cells of the right and bottom edges of the rectangle spanned by
the two prefixes. The two edges meet in an L-shaped corner, which gives the automaton its
name. There is no cap, and
there are only two moves, \mv{down} and \mv{right}, each of weight $1$. A move appends one
fresh bit to one of the strings and updates the opposite arm of the corner by a single pass
of the LCS recurrence.

\Cref{fig:corner} shows a corner of half-width $w=3$ and one move. In panel~(a) the
circled numbers are entries of the LCS table along the two arms, and the small labels are
the increments stored in $d^v$ and $d^h$. (In this example the entries are exact; in general
the automaton only tracks lower bounds for them.) A \mv{down} move collects the first
increment of the vertical arm as its reward, here $1$, and then reads a fresh bit of $X$,
which adds a row to the rectangle. Panel~(b) shows the result when the fresh bit is $1$:
the window of $X$ has moved down by one letter, the horizontal arm has been recomputed along
the new bottom row, and the corner entry has risen from $3$ to $4$. The automaton never
stores the table. \Cref{sec:automaton} shows that the two windows and the two arms are
enough to carry out this update.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.66cm,y=0.66cm]
  \fill[black!8] (0,0) rectangle (2,-2);
  \fill[blue!6] (2,0) rectangle (5,-2);
  \fill[blue!6] (0,-2) rectangle (2,-5);
  \fill[blue!12] (2,-2) rectangle (5,-5);
  \draw[black!30] (0,0) grid (5,-5);
  \draw[thick] (0,0) rectangle (5,-5);

  \foreach \l [count=\j] in {1,0,0,1,1} { \node at (\j-0.5,0.42) {$\l$}; }
  \draw[|-|] (0.05,0.95) -- (1.95,0.95) node[midway,above=1pt] {\small $B$};
  \draw[|-|] (2.05,0.95) -- (4.95,0.95) node[midway,above=1pt] {\small $y$};
  \node[font=\small] at (2.5,1.72) {$Y$};

  \foreach \l [count=\i] in {0,1,1,0,1} { \node at (-0.42,-\i+0.5) {$\l$}; }
  \draw[|-|] (-0.95,-0.05) -- (-0.95,-1.95) node[midway,left=1pt] {\small $A$};
  \draw[|-|] (-0.95,-2.05) -- (-0.95,-4.95) node[midway,left=1pt] {\small $x$};
  \node[font=\small] at (-1.75,-2.5) {$X$};

  \draw[line width=2.2pt,blue!70!black] (2,-5) -- (5,-5) -- (5,-2);

  \foreach \v [count=\j from 0] in {2,2,3,3} {
    \node[circle,draw,fill=white,inner sep=1.3pt,font=\scriptsize] at (2+\j,-5) {$\v$};
  }
  \foreach \s [count=\j] in {0,1,0} {
    \node[font=\scriptsize,below=3pt,blue!70!black] at (1.5+\j,-5) {$+\s$};
  }

  \foreach \v [count=\i from 0] in {2,3,3} {
    \node[circle,draw,fill=white,inner sep=1.3pt,font=\scriptsize] at (5,-2-\i) {$\v$};
  }
  \foreach \s [count=\i] in {1,0,0} {
    \node[font=\scriptsize,right=3pt,blue!70!black] at (5,-1.5-\i) {$+\s$};
  }

  \node[font=\scriptsize,above right] at (5,-2) {$c_v=2$};
  \node[font=\scriptsize,below left] at (2,-5) {$c_h=2$};
  \node[font=\footnotesize,fill=black!8,inner sep=1pt] at (1,-1) {$A\times B$};
  \node[font=\footnotesize,fill=blue!12,inner sep=1pt] at (3.5,-3.5) {$x\times y$};
  \node[font=\small] at (2.5,-7.2) {(a) a corner of half-width $3$};

  \begin{scope}[shift={(10.2,0)}]
  \fill[black!8] (0,0) rectangle (2,-3);
  \fill[blue!6] (2,0) rectangle (5,-3);
  \fill[blue!6] (0,-3) rectangle (2,-6);
  \fill[blue!12] (2,-3) rectangle (5,-6);
  \draw[black!30] (0,0) grid (5,-6);
  \draw[thick] (0,0) rectangle (5,-6);
  \draw[line width=1.1pt,orange!85!black] (0,-5) rectangle (5,-6);

  \foreach \l [count=\j] in {1,0,0,1,1} { \node at (\j-0.5,0.42) {$\l$}; }
  \draw[|-|] (0.05,0.95) -- (1.95,0.95) node[midway,above=1pt] {\small $B$};
  \draw[|-|] (2.05,0.95) -- (4.95,0.95) node[midway,above=1pt] {\small $y$};
  \node[font=\small] at (2.5,1.72) {$Y$};

  \foreach \l [count=\i] in {0,1,1,0,1} { \node at (-0.42,-\i+0.5) {$\l$}; }
  \node[text=orange!85!black] at (-0.42,-5.5) {$\mathbf{1}$};
  \draw[|-|] (-0.95,-0.05) -- (-0.95,-2.95) node[midway,left=1pt] {\small $A'$};
  \draw[|-|] (-0.95,-3.05) -- (-0.95,-5.95) node[midway,left=1pt] {\small $x'$};
  \node[font=\small] at (-1.75,-3.0) {$X$};

  \draw[line width=2.2pt,blue!70!black] (2,-6) -- (5,-6) -- (5,-3);

  \foreach \v [count=\j from 0] in {2,2,3,4} {
    \node[circle,draw,fill=white,inner sep=1.3pt,font=\scriptsize] at (2+\j,-6) {$\v$};
  }
  \foreach \s [count=\j] in {0,1,1} {
    \node[font=\scriptsize,below=3pt,blue!70!black] at (1.5+\j,-6) {$+\s$};
  }

  \foreach \v [count=\i from 0] in {3,3,3} {
    \node[circle,draw,fill=white,inner sep=1.3pt,font=\scriptsize] at (5,-3-\i) {$\v$};
  }
  \foreach \s [count=\i] in {0,0,1} {
    \node[font=\scriptsize,right=3pt,blue!70!black] at (5,-2.5-\i) {$+\s$};
  }

  \node[font=\scriptsize,above right] at (5,-3) {$c_v'=3$};
  \node[font=\scriptsize,below left] at (2,-6) {$c_h'=2$};
  \node[font=\footnotesize,fill=black!8,inner sep=1pt] at (1,-1.5) {$A'\times B$};
  \node[font=\footnotesize,fill=blue!12,inner sep=1pt] at (3.5,-4.5) {$x'\times y$};
  \node[font=\small] at (2.5,-7.2) {(b) after \mv{down} with fresh bit $1$};
  \end{scope}
\end{tikzpicture}
\caption{(a) The balanced corner of half-width $w=3$ for $A=01$, $B=10$, $x=101$, $y=011$
(\cref{ex:corner}). Circled values are $\lcs(A\,\pre{x}{i},By)$ on the vertical leg
($c_v=2$, $d^v=100$) and $\lcs(Ax,B\,\pre{y}{j})$ on the horizontal leg ($c_h=2$,
$d^h=010$), meeting at the corner value $c_v+s_v=c_h+s_h=3$. (b) The same corner after a
\mv{down} move that reads the fresh bit $1$ (outlined row). The reward $d^v_1=1$ has been
added to $c_v$, the oldest window letter has passed into the prefix ($A'=011$, $x'=011$),
and the arms are now $d^v=001$ and $d^h=011$.}\label{fig:corner}
\end{figure}

The symmetric, uncapped geometry pays off in several ways. The state space has a Klein
four-group of symmetries (swap $X$ and $Y$, or flip all bits). It also admits what we call
\emph{two-sided leading-ones erasure}: window letters that sit behind a run of initial
$1$-steps on either arm can never influence a later transition, so they may be set to zero.
Every move has weight $1$, so soundness is a one-step induction, and alternating blocks of
$w$ \mv{down} moves and $w$ \mv{right} moves give a short proof that the best certifiable
rate tends to $\gamma$ as $w\to\infty$. Finally, whenever the two arm heights differ by
$1$, advancing the taller arm restores balance within at most $w$ steps. Contracting these
forced chains lets us store only balanced states, which cuts the state count by a further
factor of about $2.4$ with no loss of rigor. Across $W=16,\dots,24$ the number of stored
states grows by a factor of roughly $2.7$ per unit of $W$, against $4$ for window pairs,
and this is what brings a width-$24$ certificate, and a bound above $0.8$, within reach of
a single workstation.

\subsection*{Main results}
We call a bound \emph{certified} when it follows from a finite system of integer
inequalities, recorded in an explicit certificate, that has been checked independently of
the solver that produced it. The check is carried out either inside the Lean~4 kernel
(\cref{thm:main-kernel}) or by a standalone verifier working in exact arithmetic
(\cref{thm:main-checker,thm:main-kary}).

A \emph{corner certificate} of half-width $w$ (\cref{def:cert}) assigns an integer potential
$u(s)\in\{0,\dots,K\}$ to a closed set of corner states, in such a way that at every state
some move (\mv{down} or \mv{right}) achieves expected step reward plus potential drift at
least $R/S$. Summing this inequality over $n$ steps, where the potentials telescope
(\cref{thm:corner-main}), gives a lower bound on the diagonal maximum
$D_r=\max_{i+j=r}\lcs(\pre{X}{i},\pre{Y}{j})$, namely $\E[D_{n+2w}]\ge(R/S)\,n-K/S$.
Maximizing over the split $i+j=r$ does not raise the asymptotic growth rate above
$\gamma/2$ (\cref{prop:diag-limit}), so every corner certificate proves $\gamma\ge 2R/S$.

For binary strings we prove two bounds, which differ in how they are verified.

\begin{theorem}[Lean~4 kernel-checked up to the classical limit]\label{thm:main-kernel}
\[
  \gamma\ge\frac{13{,}325{,}854}{2^{24}}=0.794282793\ldots;
\]
in particular, $\gamma>0.794282793$. Explicitly, the Lean~4 kernel proves that for every
rational $p/q < 13{,}325{,}854/2^{24}$, $\E[L_m]/m \ge p/q$ for all sufficiently large $m$;
identifying $\lim_{m\to\infty}\E[L_m]/m$ with $\gamma\in\mathbb{R}$ is the classical
Chv\'atal--Sankoff limit~\cite{ChvatalSankoff1975}.
\end{theorem}

\begin{theorem}[computer-assisted, independently verified]\label{thm:main-checker}
\[
  \gamma\ge\frac{859{,}206{,}978}{2^{30}}=0.800198854\ldots;
\]
in particular, $\gamma>0.800198854$.
\end{theorem}

The same construction for alphabets of $3$ and $4$ letters gives the bounds
$\gamma_3>0.6955$ and $\gamma_4>0.6256$ of \cref{thm:main-kary} in \cref{sec:kary}.
\Cref{tab:trust} lists all four results with the certificate behind each and the program
that checks it.

\begin{table}[t]\centering\small
\begin{tabular}{@{}llll@{}}\toprule
Result & Bound & Certificate & Checked by\\\midrule
\Cref{thm:main-kernel} & $\gamma>0.794282793$ & $W=16$, $5.52\times10^6$ states & Lean~4 kernel\\
\Cref{thm:main-checker} & $\gamma>0.800198854$ & $W=24$, $6.05\times10^9$ states & C++ verifier\\
\Cref{thm:main-kary} & $\gamma_3>0.695551819$ & $W=16$, $4.15\times10^8$ states & C++ verifier\\
\Cref{thm:main-kary} & $\gamma_4>0.625620068$ & $W=14$, $2.60\times10^8$ states & C++ verifier\\\bottomrule
\end{tabular}
\caption{The main bounds, the certificate behind each, and the program that checks the
certificate. In every case the solver that found the certificate is
untrusted.}\label{tab:trust}
\end{table}

\paragraph{What has to be trusted.}
A certified bound rests on two things: that the certificate is valid, and that a valid
certificate implies the bound.

For \cref{thm:main-kernel}, the Lean~4 kernel checks both, using only the core library and
Lean's three standard axioms. The one step outside our core-only development is the
real-number limit $\gamma=\lim_{m\to\infty}\E[L_m]/m$ via Fekete's
lemma~\cite{ChvatalSankoff1975} (formalized in Mathlib and connected to
$\gamma\in\mathbb{R}$ in~\cite{Tomar2026}).

For \cref{thm:main-checker,thm:main-kary} the certificates are much larger and are not
checked in the kernel. Their validity is checked from scratch, in exact $128$-bit integer
arithmetic, by two standalone C++17 verifiers that share no code with the solvers
(\cref{sec:checker,sec:kary}). These verifiers are therefore part of the trusted base. That
a valid certificate implies the bound is proved in this paper
(\cref{prop:quotient,lem:eager,thm:corner-main,prop:diag-limit} for $k=2$, and
\cref{prop:kary} for $k=3,4$), and the finite parts of these reductions are also
formalized in Lean~4 (\cref{sec:lean}). \Cref{sec:discussion} says how AI tools were used
and why no bound depends on trusting their output.

\subsection*{Related work}
Upper bounds on $\gamma$ rely on different automata-theoretic or spectral
methods~\cite{DancikPaterson1995,Lueker2009}; the sharpest current upper bound,
$\gamma\le0.821963$ by Tomar~\cite{Tomar2026}, is also formalized in Lean~4. For large
alphabets of size $k$, Kiwi, Loebl, and Matou\v{s}ek~\cite{KiwiLoeblMatousek2005} proved
$\gamma_k\sqrt{k}\to2$. Finite-state lower-bound machines go back to Deken~\cite{Deken1979},
Dan\v{c}\'ik~\cite{Dancik1994}, and Baeza-Yates et al.~\cite{BaezaYates1999}, followed by
the window-pair recurrences of Lueker~\cite{Lueker2009}, Kiwi and Soto~\cite{KiwiSoto2009},
Heineman et al.~\cite{Heineman2024}, and Rosenfeld~\cite{Rosenfeld2024}. Uncontrolled Markov
chains on $0/1$ differences of the LCS table were studied by Boutet de
Monvel~\cite{BoutetDeMonvel2000} for mean-field approximations and by Bukh and
Cox~\cite{BukhCox2022} for periodic words; the same bit-difference encoding underlies
bit-parallel LCS algorithms~\cite{Crochemore2001,Hyyro2004}. To our knowledge, a symmetric
L-shaped dynamic-programming frontier has not previously been used as the state of a
certified lower-bound automaton.

\subsection*{Organization}
\Cref{sec:prelim,sec:automaton,sec:certificates,sec:computation,sec:verification,sec:results}
treat the binary case ($k=2$) in full. \Cref{sec:prelim} collects elementary facts about
the LCS and proves $\E[D_r]/r\to\gamma/2$. \Cref{sec:automaton} defines the balanced corner
automaton, works through an example, and proves that its moves and symmetries are sound.
\Cref{sec:certificates} proves that certificates are sound and complete and justifies eager
contraction. \Cref{sec:computation} describes the solver, \cref{sec:verification} the
Lean~4 formalization and the independent C++ verifier, and \cref{sec:results} the binary
bounds and a comparison with earlier methods. \Cref{sec:kary} extends the construction to
alphabets of sizes $k=3,4$, and \cref{sec:discussion} closes with open directions and data
availability. Three arguments that are not needed to follow the main line are deferred
to appendices: the proof that canonical representatives suffice (\cref{app:quotient}),
the proof of completeness (\cref{app:complete}), and a sketch of the limit argument used
in Lean (\cref{app:bridge}). \Cref{app:data} collects certificate parameters,
implementation statistics, and file digests.

\section{Preliminaries}\label{sec:prelim}

Words are finite strings over $\bits$; $\varepsilon$ is the empty word, $|u|$ the length of
$u$, $uv$ concatenation, and $\pre{u}{i}:=u_1\cdots u_{\min(i,|u|)}$ the prefix of at most
$i$ letters (so $\pre{u}{i}=u$ when $i\ge|u|$, matching Lean's \code{List.take}). For a
predicate $P$, $\ind{P}\in\bits$ is its indicator.

\begin{lemma}\label[lemma]{lem:lcs-basic}
For all words $u,u',v,v'\in\bits^*$ and bits $a,b\in\bits$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\lcs(u,v)=\lcs(v,u)$ and $\lcs(u,v)\le\min(|u|,|v|)$;
\item $\lcs(u,v)\le\lcs(ua,v)$, $\lcs(u,v)\le\lcs(au,v)$, and symmetrically in $v$;
\item $\lcs(uu',vv')\ge\lcs(u,v)+\lcs(u',v')$;
\item $\lcs(ua,va)=1+\lcs(u,v)$, and $\lcs(ua,vb)=\max\bigl(\lcs(u,vb),\lcs(ua,v)\bigr)$ when
$a\ne b$;
\item $\lcs(ua,v)\le\lcs(u,v)+1$, and changing one letter of $u$ (or symmetrically of $v$)
changes $\lcs(u,v)$ by at most $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(a) and~(b) are immediate from the definition of common subsequences (and $\varepsilon$
is a common subsequence of length~$0$, so $\lcs(u,v)\ge0$); for~(c), concatenating a longest
common subsequence of $(u,v)$ with one of $(u',v')$ gives a common subsequence of $(uu',vv')$
across the two disjoint blocks. For~(d), when $a=b$ the bound ``$\ge$'' follows from~(c), while
deleting the last letter of any nonempty common subsequence of $ua$ and $va$ leaves a common
subsequence of $u$ and $v$; when $a\ne b$, fix a common subsequence $z$ of $(ua,vb)$: if an embedding of
$z$ into $ua$ omits the final $a$ then $z$ is a common subsequence of $(u,vb)$, whereas if it
uses the final $a$ then $z$ ends in $a\ne b$, so its embedding into $vb$ cannot use the final
$b$ and $z$ is a common subsequence of $(ua,v)$ (with ``$\ge$'' holding by~(b)). For~(e), dropping the final $a$ if matched in a longest
common subsequence of $(ua,v)$ loses at most $1$; replacing one letter of $u$ deletes at
most one match from any common subsequence of the old pair (and vice versa), so $\lcs(u,v)$
changes by at most $1$ (and symmetrically in $v$ by~(a)).
\end{proof}

Write $L_{i,j}=\lcs(\pre{X}{i},\pre{Y}{j})$, so $L_m=L_{m,m}$. Because our automaton
advances either $X$ or $Y$ by one letter at each step, after $r$ steps it has read $r$
letters in total, but the split $(i,j)$ with $i+j=r$ is random. It therefore lower-bounds
the \emph{diagonal maximum} (the diagonal LCS of Dan\v{c}\'ik~\cite{Dancik1994} and
Lueker~\cite{Lueker2009})
\[
  D_r=\max_{i+j=r}L_{i,j}\qquad(r\ge0).
\]
By \cref{lem:lcs-basic}(a),(b), $D_r$ depends only on $X_1,\dots,X_r,Y_1,\dots,Y_r$ and
satisfies $D_r\le D_{r+1}$, $D_{2m}\ge L_m$, and $D_r\le r/2$. The next two results show
that maximizing over the split $i+j=r$ does not raise the asymptotic rate above $\gamma/2$.

\begin{lemma}\label[lemma]{lem:rect}
For all $i,j\ge0$, $\E[L_{i,j}]\le\gamma\,(i+j)/2$.
\end{lemma}

\begin{proof}
By distributional symmetry and \cref{lem:lcs-basic}(a), $\E[L_{j,i}]=\E[L_{i,j}]$. Splitting
$\pre{X}{i+j}$ after $i$ bits and $\pre{Y}{i+j}$ after $j$ bits, \cref{lem:lcs-basic}(c)
gives $\E[L_{i+j}]\ge\E[L_{i,j}]+\E[L_{j,i}]=2\E[L_{i,j}]$. Since
$\E[L_{i+j}]\le\gamma(i+j)$, the claim follows.
\end{proof}

\begin{proposition}\label[proposition]{prop:diag-limit}
For every $r\ge1$,
\[
  \E\bigl[L_{\lfloor r/2\rfloor}\bigr]\;\le\;\E[D_r]\;\le\;\frac{\gamma r}{2}+\sqrt{r\ln(r+1)}+\frac12.
\]
Consequently, $\E[D_r]/r\to\gamma/2$ as $r\to\infty$.
\end{proposition}

\begin{proof}
The lower bound follows from $D_r\ge D_{2\lfloor r/2\rfloor}\ge L_{\lfloor r/2\rfloor}$. For
the upper bound, fix a split $i+j=r$. Since $L_{i,j}$ is a function of $r$ independent bits
that changes by at most $1$ when any single bit is flipped (\cref{lem:lcs-basic}(a),(e)),
McDiarmid's inequality~\cite{McDiarmid1989} gives
$\P(L_{i,j}-\E[L_{i,j}]\ge s)\le e^{-2s^2/r}$ for $s>0$. Combining this with
\cref{lem:rect} and taking a union bound over all $r+1$ splits gives
\[
  \P\Bigl(D_r\ge\frac{\gamma r}{2}+s\Bigr)\le(r+1)e^{-2s^2/r}.
\]
Setting $s=\sqrt{r\ln(r+1)}$ makes the right-hand side $1/(r+1)$. Since $D_r\le r/2$,
splitting on the event $\{D_r\ge\gamma r/2+s\}$ gives
$D_r\le(\frac{\gamma r}{2}+s)+\frac{r}{2}\ind{D_r\ge\gamma r/2+s}$; taking expectations yields
\[
  \E[D_r]\le\frac{\gamma r}{2}+s+\frac{r}{2}\cdot\frac{1}{r+1}
  <\frac{\gamma r}{2}+\sqrt{r\ln(r+1)}+\frac12.
\]
Dividing by $r$ and letting $r\to\infty$ gives $\E[D_r]/r\to\gamma/2$.
\end{proof}

\begin{corollary}\label[corollary]{cor:diag-gamma}
If there exist constants $r_0,k_0\in\mathbb{R}$ and $w\ge0$ such that
$\E[D_{n+2w}]\ge r_0 n-k_0$ for all $n\ge1$, then $\gamma\ge 2r_0$.
\end{corollary}

\begin{proof}
Divide by $n+2w$ and let $n\to\infty$ using \cref{prop:diag-limit}.
\end{proof}

\section{The balanced corner automaton}\label{sec:automaton}

Consider the dynamic-programming table for the LCS of two prefixes $Ax$ and $By$, where $x$
and $y$, each of length $w$, are the most recently read letters of $X$ and $Y$. Adjacent
entries in any row or column of an LCS table differ by $0$ or $1$
(\cref{lem:lcs-basic}(b),(e)). The automaton does not keep the table. It remembers only the
\emph{bottom-right L-shaped boundary}, of length $w$ in each direction (\cref{fig:corner}):
the two windows $x,y\in\bits^w$, together with two binary step vectors $d^v,d^h\in\bits^w$
that record increments along the right and bottom edges of the rectangle. The table values
$c_v,c_h$ at the two ends of the L grow with the strings and are \emph{not} part of the
finite state. They appear only in the soundness analysis. \Cref{tab:notation}
collects the notation used from here on.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lp{0.72\textwidth}@{}}\toprule
Symbol & Meaning\\\midrule
$X$, $Y$, $\pre{X}{i}$ & the two random strings, and the prefix $X_1\cdots X_i$\\
$L_{i,j}$, $L_n$ & $\lcs(\pre{X}{i},\pre{Y}{j})$, and $L_{n,n}$\\
$D_r$ & the diagonal maximum $\max_{i+j=r}L_{i,j}$\\
$\gamma$, $\gamma_k$ & the Chv\'atal--Sankoff constant for $2$ letters and for $k$ letters\\
$w$, $W=2w$ & half-width and width of the corner\\
$x$, $y$ & windows: the last $w$ letters read from $X$ and from $Y$\\
$A$, $B$ & the prefixes read before the windows\\
$d^v$, $d^h$ & arms: the $0/1$ increments along the right and bottom edges\\
$s_v$, $s_h$ & arm heights: the number of $1$-bits in $d^v$ and in $d^h$\\
$c_v$, $c_h$ & leg bases: the table values where the arms begin (not stored)\\
$\rho$, $\kappa$ & row update and carry (\cref{def:rowstep})\\
$\delta_\alpha(s,b)$, $r_\alpha$ & successor and reward of the move
  $\alpha\in\{\mv{down},\mv{right}\}$ on fresh bit $b$ (\cref{def:moves})\\
$\ell(d)$ & number of leading $1$-bits of an arm $d$\\
$\operatorname{canon}(s)$ & canonical representative of a state (\cref{sec:symmetries})\\
$u$, $S$, $R$, $K$ & potential, scale, rate, and potential bound of a certificate, which
  proves $\gamma\ge 2R/S$ (\cref{def:cert})\\
$\mathcal{B}_w$, $U$ & balanced states, and the potential of a contracted certificate
  (\cref{sec:eager})\\
$\lambda_b$, $\mathcal{L}_\alpha(s,b)$ & length of the forced chain on branch $b$, and its
  $2^{\lambda_b}$ balanced leaves\\\bottomrule
\end{tabular}
\caption{Main notation.}\label{tab:notation}
\end{table}

Fix a half-width $w\ge1$; the total frontier width is $W=2w$.

\begin{definition}\label[definition]{def:state}
A \emph{corner state} is a quadruple $(x,y,d^v,d^h)$ with windows $x,y\in\bits^w$ and
\emph{arms} $d^v,d^h\in\bits^w$. Write their prefix sums as
$V_i=\sum_{r=1}^i d^v_r$ and $H_j=\sum_{r=1}^j d^h_r$ for $0\le i,j\le w$, and their total
heights as $s_v=V_w$ and $s_h=H_w$.

For consumed prefixes $A,B\in\bits^*$ and nonnegative integers $c_v,c_h$ (the \emph{leg
bases}), the corner $(x,y,d^v,d^h)$ is \emph{valid for $(c_v,c_h;A,B)$} if
\begin{align}
  c_v+s_v &= c_h+s_h, \label{eq:compat}\\
  c_v+V_i &\le \lcs(A\,\pre{x}{i},\;B\,y) &&\qquad(0\le i\le w),\label{eq:valid-v}\\
  c_h+H_j &\le \lcs(A\,x,\;B\,\pre{y}{j}) &&\qquad(0\le j\le w).\label{eq:valid-h}
\end{align}
\end{definition}

Equation~\eqref{eq:compat} says that the two staircases meet at the same value at the
bottom-right corner $(|Ax|,|By|)$, and~\eqref{eq:valid-v} and~\eqref{eq:valid-h} say that
both staircases lie at or below the true LCS table. Since $s_v,s_h\ge0$, each of $c_v$ and
$c_h$ is at most $c_v+s_v=c_h+s_h\le\lcs(Ax,By)$, and adding the two bounds gives
\begin{equation}\label{eq:base-bound}
  (x,y,d^v,d^h)\text{ valid for }(c_v,c_h;A,B)\quad\Longrightarrow\quad
  c_v+c_h\le 2\lcs(Ax,By).
\end{equation}
The definition is also symmetric under swapping the two strings: $(x,y,d^v,d^h)$ is valid
for $(c_v,c_h;A,B)$ if and only if $(y,x,d^h,d^v)$ is valid for $(c_h,c_v;B,A)$. We refer
to this as \emph{swap symmetry}.

\subsection{The uncapped row update and moves}

A \mv{down} move reads one fresh bit $b$ from $X$, so the rectangle of \cref{fig:corner}
grows downward by one row. The oldest window letter $x_1$ passes into $A$, its increment
$d^v_1$ is added to $c_v$, and $b$ enters at the bottom of the window $x$. One pass of the
standard LCS recurrence along the bottom edge then computes the new horizontal staircase
$d^h$ and tells us whether the bottom-right corner rose by $0$ or by $1$. This $0/1$
\emph{carry} becomes the new last increment of $d^v$. A \mv{right} move is the mirror image,
reading a bit from $Y$.

\begin{definition}\label[definition]{def:rowstep}
Given a fresh bit $b\in\bits$, a window $t=t_1\cdots t_w\in\bits^w$, and an arm
$d=d_1\cdots d_w\in\bits^w$, define integers $T_j$ and $N_j$ for $0\le j\le w$ by
$T_0=N_0=0$ and, for $j=1,\dots,w$,
\begin{align*}
  T_j &= T_{j-1}+d_j,\\
  N_j &= \max\bigl(N_{j-1},\;T_j,\;T_{j-1}+\ind{b=t_j}\bigr),\\
  g_j &= N_j-N_{j-1}\in\bits.
\end{align*}
We define the updated arm $\rho(b,t,d):=g_1\cdots g_w\in\bits^w$ and the \emph{carry}
$\kappa(b,t,d):=N_w-T_w\in\bits$.
\end{definition}

The three terms inside $\max(N_{j-1},T_j,T_{j-1}+\ind{b=t_j})$ are the three standard LCS
transitions along a row: skip $t_j$, skip $b$, or match $b$ with $t_j$ across the diagonal.
An induction on $j$ shows that $0\le N_j-T_j\le 1$ and $N_j-N_{j-1}\in\bits$ at every cell:
if $0\le N_{j-1}-T_{j-1}\le 1$, then
$T_j\le N_j\le\max(T_{j-1}+1,T_j,T_{j-1}+1)\le T_j+1$ and
$N_{j-1}\le N_j\le\max(N_{j-1},N_{j-1}+1,N_{j-1}+1)=N_{j-1}+1$. Hence
$\rho(b,t,d)\in\bits^w$, $\kappa(b,t,d)\in\bits$, and
$\sum_{j=1}^w \rho(b,t,d)_j = \sum_{j=1}^w d_j + \kappa(b,t,d)$. This same uncapped
recurrence appears verbatim in our Lean~4 formalization, in the Rust solver, and in the
independent C++ verifier.

\begin{definition}\label[definition]{def:moves}
Let $s=(x,y,d^v,d^h)$ be a corner state, with $x=x_1x'$, $y=y_1y'$, $d^v=d^v_1(d^v)'$, and
$d^h=d^h_1(d^h)'$.
\begin{itemize}[leftmargin=2em]
\item \mv{down}: reward $d^v_1$; upon reading a fresh bit $b\in\bits$ for $X$, the successor
is
\[
  \delta_{\mv{down}}(s,b)
  =\bigl(x'b,\;y,\;(d^v)'\,\kappa(b,y,d^h),\;\rho(b,y,d^h)\bigr).
\]
\item \mv{right}: reward $d^h_1$; upon reading a fresh bit $b\in\bits$ for $Y$, the
successor is
\[
  \delta_{\mv{right}}(s,b)
  =\bigl(x,\;y'b,\;\rho(b,x,d^v),\;(d^h)'\,\kappa(b,x,d^v)\bigr).
\]
\end{itemize}
A \emph{start state} is $(x,y,0^w,0^w)$ for any $x,y\in\bits^w$.
\end{definition}

Each move changes the height gap $s_h-s_v$ in a simple way. On \mv{down}, both arms gain
$\kappa(b,y,d^h)$ and $d^v$ loses $d^v_1$, so $(s_h'-s_v')=(s_h-s_v)+d^v_1$; on
\mv{right}, $(s_h'-s_v')=(s_h-s_v)-d^h_1$. This observation is the basis of the contraction
in \cref{sec:eager}.

\begin{example}\label[example]{ex:corner}
Take $w=3$ and the state $(x,y,d^v,d^h)=(101,011,100,010)$, which is valid with equality for
$(2,2;01,10)$ (\cref{fig:corner}). A \mv{down} move banks reward $d^v_1=1$ into $c_v$
($c_v'=3$, $c_h'=2$), shifts $x_1=1$ into $A$ ($A'=011$), and updates $d^h=010$ along
$y=011$:
\begin{itemize}[leftmargin=2em]
\item If $b=0$: $\rho(0,011,010)=100$ with carry $\kappa=0$. The successor is
$(010,011,000,100)$; its claimed vertical values $(3,3,3,3)$ and horizontal values
$(2,3,3,3)$ equal the true LCS entries.
\item If $b=1$: $\rho(1,011,010)=011$ with carry $\kappa=1$. The successor is
$(011,011,001,011)$; its claimed vertical values $(3,3,3,4)$ and horizontal values
$(2,2,3,4)$ are again exact.
\end{itemize}
The starting state is height-balanced ($s_v=s_h=1$), and both \mv{down} children have
$s_h'-s_v'=1=d^v_1$, as the gap formula above predicts.
\end{example}

\subsection{Soundness of the moves}

\begin{lemma}\label[lemma]{lem:row-valid}
In \cref{def:rowstep}, let $U,V\in\bits^*$ and $c\ge0$ satisfy
$c+T_j\le\lcs(U,V\,\pre{t}{j})$ for all $0\le j\le w$. Then
$c+N_j\le\lcs(Ub,V\,\pre{t}{j})$ for all $0\le j\le w$.
\end{lemma}

\begin{proof}
We induct on $j$. For $j=0$, $c+N_0=c+T_0\le\lcs(U,V)\le\lcs(Ub,V)$ by
\cref{lem:lcs-basic}(b). For $j\ge1$, write $V_j=V\,\pre{t}{j}$ and check each of the three
terms inside $N_j=\max(N_{j-1},T_j,T_{j-1}+\ind{b=t_j})$:
\begin{itemize}[leftmargin=2em]
\item $c+N_{j-1}\le\lcs(Ub,V_{j-1})\le\lcs(Ub,V_j)$ by induction and \cref{lem:lcs-basic}(b);
\item $c+T_j\le\lcs(U,V_j)\le\lcs(Ub,V_j)$ by hypothesis and \cref{lem:lcs-basic}(b);
\item if $b=t_j$, then $c+T_{j-1}+1\le\lcs(U,V_{j-1})+1=\lcs(Ub,V_{j-1}b)=\lcs(Ub,V_j)$ by
\cref{lem:lcs-basic}(d), whereas if $b\ne t_j$ the third term is $c+T_{j-1}\le c+T_j$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Move soundness]\label{thm:move-sound}
Suppose $s=(x,y,d^v,d^h)$ is valid for $(c_v,c_h;A,B)$. Then for every $b\in\bits$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\delta_{\mv{down}}(s,b)$ is valid for $(c_v+d^v_1,\;c_h;\;Ax_1,\;B)$;
\item $\delta_{\mv{right}}(s,b)$ is valid for $(c_v,\;c_h+d^h_1;\;A,\;By_1)$.
\end{enumerate}
Every start state $(x,y,0^w,0^w)$ is valid for $(0,0;\varepsilon,\varepsilon)$.
\end{theorem}

\begin{proof}
For~(a), put $c_v'=c_v+d^v_1$, $\tilde{x}=x'b$, $\tilde{d}^v=(d^v)'\,\kappa(b,y,d^h)$, and
$\tilde{d}^h=\rho(b,y,d^h)$, and note that $(Ax_1)\tilde{x}=(Ax)b$. We check the three
conditions of \cref{def:state}:
\begin{itemize}[leftmargin=2em]
\item \emph{Corner compatibility~\eqref{eq:compat}:} Since
$\tilde{s}_h=s_h+\kappa(b,y,d^h)$ and $\tilde{s}_v=s_v-d^v_1+\kappa(b,y,d^h)$, we have
$c_v'+\tilde{s}_v=c_v+s_v+\kappa(b,y,d^h)=c_h+s_h+\kappa(b,y,d^h)=c_h+\tilde{s}_h$.
\item \emph{Horizontal leg~\eqref{eq:valid-h}:} Apply \cref{lem:row-valid} with $U=Ax$,
$V=B$, $c=c_h$, $t=y$, and $d=d^h$.
\item \emph{Vertical leg~\eqref{eq:valid-v}:} For $0\le i<w$, the first $i$ steps of
$\tilde{d}^v$ are simply steps $2,\dots,i+1$ of the old vertical arm, so
$(Ax_1)\pre{\tilde{x}}{i}=A\,\pre{x}{i+1}$ and
$c_v'+\tilde{V}_i=c_v+V_{i+1}\le\lcs(A\,\pre{x}{i+1},By)$. At the corner $i=w$,
$c_v'+\tilde{V}_w=c_h+\tilde{H}_w\le\lcs((Ax)b,By)$ by the horizontal bound at $j=w$.
\end{itemize}
Part~(b) follows from~(a) by swap symmetry, and start states are valid since $\lcs\ge0$.
\end{proof}

\subsection{Exact symmetries and dead-letter erasure}\label{sec:symmetries}

Two kinds of redundancy let us shrink the state space without affecting any transition.
The first is symmetry. Swapping $X$ and $Y$, or flipping all bits ($0\leftrightarrow 1$),
does not change which letters match, and these two operations generate a Klein four-group.
The second is that some window letters stop mattering. When an arm begins with a run of
$1$-bits, the staircase is already climbing as fast as any LCS row can climb, by $1$ per
cell. Matching a fresh bit there cannot push the row any higher, and the leading $1$-bits
stay $1$-bits until they slide off the front of the window. The window letters behind
leading $1$-bits on \emph{either} arm are therefore permanently \emph{dead}; the remaining
positions we call \emph{live}.

Formally, write $\bar{t}$ for the bitwise complement of $t\in\bits^w$, let
$\ell(d)=\max\{r\ge0:d_1=\dots=d_r=1\}$ be the number of leading $1$-bits of $d$, and let
$\operatorname{zeroLead}_1(t,d)$ be obtained from $t$ by setting $t_1=\dots=t_{\ell(d)}:=0$.

\begin{proposition}\label[proposition]{prop:sym}
For all $b\in\bits$ and $t,d\in\bits^w$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Bit complement:} $\rho(\bar{b},\bar{t},d)=\rho(b,t,d)$ and
$\kappa(\bar{b},\bar{t},d)=\kappa(b,t,d)$.
\item \emph{Leading-ones erasure:}
\begin{align*}
  \rho\bigl(b,\operatorname{zeroLead}_1(t,d),d\bigr)&=\rho(b,t,d),\\
  \kappa\bigl(b,\operatorname{zeroLead}_1(t,d),d\bigr)&=\kappa(b,t,d).
\end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(a) is immediate since $[\bar{b}=\bar{t}_j]=[b=t_j]$. For~(b), induct on
$j\le\ell(d)$: whenever $N_{j-1}=T_{j-1}$ and $d_j=1$, we have $T_j=T_{j-1}+1$ and
$N_j=\max(T_{j-1},T_{j-1}+1,T_{j-1}+\ind{b=t_j})=T_{j-1}+1=T_j$, regardless of $t_j$. Thus
$t_1,\dots,t_{\ell(d)}$ never affect $\rho$ or $\kappa$.
\end{proof}

We use \cref{prop:sym} and swap symmetry to pick one representative from each class of
equivalent states. Apply two-sided leading-ones erasure
\[
  (x,y,d^v,d^h)\;\longmapsto\;\bigl(\operatorname{zeroLead}_1(x,d^v),\;\operatorname{zeroLead}_1(y,d^h),\;d^v,\;d^h\bigr)
\]
to each of the four Klein four-group images
\[
  \bigl\{(x,y,d^v,d^h),\;(\bar{x},\bar{y},d^v,d^h),\;(y,x,d^h,d^v),\;(\bar{y},\bar{x},d^h,d^v)\bigr\}
\]
and take the lexicographically smallest result as the canonical representative
$\operatorname{canon}(s)$. (Dead letters are erased \emph{after} forming each Klein-4 image,
so that bit complement cannot turn an erased $0$ back into a $1$.) In \cref{ex:corner}, for
instance, $d^v=100$ has $\ell(d^v)=1$, so $x_1$ is already dead and is zeroed when the state
is stored.

Our Lean checkers and C++ verifiers store only canonical representatives, so we need to
know that the transitions are compatible with $\operatorname{canon}$. Write
$s\sim\tilde{s}$ when $\tilde{s}$ is obtained from one of the four Klein-4 images of $s$ by
altering only dead window positions ($i\le\ell(d^v)$ and $j\le\ell(d^h)$). Erased positions
never matter again on later steps, for two reasons: $\rho$ never shortens a leading run of
$1$-bits, and shifting an arm left by one cell drops at most its first $1$-bit, which is
the very cell whose window letter slides off the front.

\begin{proposition}[Canonical quotient equivariance]\label[proposition]{prop:quotient}
For every half-width $w\ge1$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item The relation $\sim$ is an equivalence relation on $\bits^{4w}$ satisfying
$s\sim\tilde{s}\iff\operatorname{canon}(s)=\operatorname{canon}(\tilde{s})$, and in
particular $s\sim\operatorname{canon}(s)$ for every $s\in\bits^{4w}$.
\item For all $b,\kappa\in\bits$ and $t,d=d_1d'\in\bits^w$, we have
$\ell\bigl(\rho(b,t,d)\bigr)\ge\ell(d)$ and $\ell(d'\kappa)\ge\ell(d)-1$. Consequently,
whenever $s\sim\tilde{s}$, the corresponding Klein-4 move bijection
$\alpha\leftrightarrow\tilde{\alpha}$ (swapping \mv{down} and \mv{right} if the arms were
swapped) and bit bijection $b\leftrightarrow\tilde{b}$ (complementing $b$ if bits were
complemented) satisfy $r_\alpha(s)=r_{\tilde{\alpha}}(\tilde{s})$ and
$\delta_\alpha(s,b)\sim\delta_{\tilde{\alpha}}(\tilde{s},\tilde{b})$ for each $b\in\bits$.
\end{enumerate}
In particular, any potential $u_{\mathrm{canon}}$ verified on a canonical set
$\mathcal{M}_{\mathrm{canon}}$ containing all canonical start states extends via
$u(s):=u_{\mathrm{canon}}(\operatorname{canon}(s))$ to a valid raw certificate on
$\mathcal{M}:=\{s:\operatorname{canon}(s)\in\mathcal{M}_{\mathrm{canon}}\}$ with the same
parameters $(S,R,K)$.
\end{proposition}

The proof is a direct check of these claims and is given in \cref{app:quotient}.

\section{Certificates, soundness, completeness, and contraction}\label{sec:certificates}

A certificate is a finite table of integers, and this section explains why such a table
proves an asymptotic lower bound on $\gamma$. The table assigns to each state $s$ of the
automaton a potential $u(s)\in\{0,\dots,K\}$, to be read as the value $u(s)/S$ for a fixed
integer scale $S$. Suppose that at every state $s$, some move
$\alpha\in\{\mv{down},\mv{right}\}$ with successors $s_0=\delta_\alpha(s,0)$ and
$s_1=\delta_\alpha(s,1)$ gains at least $R/S$: its immediate reward $r_\alpha/2$ plus the
expected next potential $\frac12(u(s_0)+u(s_1))/S$ is at least $u(s)/S+R/S$. Clearing the
denominator $2S$ turns this into a single integer inequality per state:
\[
  2\bigl(u(s)+R\bigr)\;\le\;S\,r_\alpha + u\bigl(\delta_\alpha(s,0)\bigr) + u\bigl(\delta_\alpha(s,1)\bigr).
\]
When we follow the chosen moves for $n$ random steps, the intermediate potentials
telescope, and what remains is an average reward of at least $R/S$ per step, up to a total
error of at most $K/S$.

\begin{definition}\label[definition]{def:cert}
A \emph{corner certificate} of half-width $w$ consists of integers $S>0$, $R\ge0$, $K\ge0$,
a set $\mathcal{M}\subseteq\bits^{4w}$ of corner states, and a potential
$u:\mathcal{M}\to\{0,\dots,K\}$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $(x,y,0^w,0^w)\in\mathcal{M}$ for all $x,y\in\bits^w$;
\item for every $s=(x,y,d^v,d^h)\in\mathcal{M}$, at least one move
$\alpha\in\{\mv{down},\mv{right}\}$ (with reward $r_\alpha=d^v_1$ if $\alpha=\mv{down}$ and
$r_\alpha=d^h_1$ if $\alpha=\mv{right}$) satisfies $\delta_\alpha(s,0),\delta_\alpha(s,1)\in\mathcal{M}$ and
\begin{equation}\label{eq:cert-step}
  2\bigl(u(s)+R\bigr)\;\le\;S\,r_\alpha + u\bigl(\delta_\alpha(s,0)\bigr) + u\bigl(\delta_\alpha(s,1)\bigr).
\end{equation}
\end{enumerate}
\end{definition}

Because every move has weight $1$, no side condition such as $u+R\le K$ is needed; the
uniform bound $0\le u(s)\le K$ is enough.

\subsection{Soundness}

\begin{theorem}\label{thm:corner-main}
Given a corner certificate $(S,R,K,\mathcal{M},u)$ of half-width $w$, for all $n\ge0$ and
$m\ge n+w$,
\begin{equation}\label{eq:main-sum}
  4^m\,R\,n\;\le\;S\sum_{X,Y\in\bits^m}\max_{i+j=n+2w}\lcs(\pre{X}{i},\pre{Y}{j})\;+\;4^m K.
\end{equation}
In particular, taking $m=n+2w$ gives $\E[D_{n+2w}]\ge(R/S)\,n-K/S$ for all $n\ge0$, and
hence $\gamma\ge 2R/S$.
\end{theorem}

\begin{proof}
For $n\ge0$, fixed prefixes $A,B\in\bits^*$, and windows $x,y\in\bits^w$, let
\[
  \bar{F}_n(A,B,x,y)
  :=\E\Bigl[\max_{i+j=n}\lcs\bigl(Ax\,\pre{X}{i},\;By\,\pre{Y}{j}\bigr)\Bigr],
\]
where $X,Y$ are independent sequences of i.i.d.\ uniform bits (so $\bar{F}_n$ depends only
on the first $n$ bits of each sequence and is a finite average over $\bits^n\times\bits^n$).
We prove by induction on $n\ge0$ that for all $A,B\in\bits^*$, all $c_v,c_h\ge0$, and every
state $s=(x,y,d^v,d^h)\in\mathcal{M}$ valid for $(c_v,c_h;A,B)$,
\begin{equation}\label{eq:ind-claim}
  S\,\frac{c_v+c_h}{2}+R\,n+u(s)\;\le\;S\,\bar{F}_n(A,B,x,y)+K.
\end{equation}
(The Lean~4 proof in \code{Sound.lean} runs the same induction with denominators cleared,
multiplying through by $2^{p+q+1}$ on finite suffixes of lengths $p,q\ge n$.)

\emph{Base case ($n=0$).} Since $\pre{X}{0}=\pre{Y}{0}=\varepsilon$, we have
$\bar{F}_0(A,B,x,y)=\lcs(Ax,By)\ge(c_v+c_h)/2$ by~\eqref{eq:base-bound}, and $u(s)\le K$.

\emph{Inductive step ($n\to n+1$).} Pick a move $\alpha$ witnessing \cref{def:cert}(2) at
$s$; by swap symmetry we may assume $\alpha=\mv{down}$ (reward $d^v_1$). Write $X=bX'$ where
the first bit $b=X_1\in\bits$ is uniform and independent of $(X',Y)$. Restricting the
maximum in $\bar{F}_{n+1}(A,B,x,y)$ to splits $(i+1)+j=n+1$ that consume at least $b$, and
noting that $(Ax)\pre{(bX')}{i+1}=(Ax_1)(x'b)\pre{X'}{i}$, conditioning on $b\in\bits$ gives
\[
  \bar{F}_{n+1}(A,B,x,y)
  \;\ge\;\frac12\Bigl(\bar{F}_n(Ax_1,B,x'0,y)+\bar{F}_n(Ax_1,B,x'1,y)\Bigr).
\]
By \cref{thm:move-sound}(a), each child $s_b:=\delta_{\mv{down}}(s,b)\in\mathcal{M}$ is valid
for $(c_v+d^v_1,c_h;Ax_1,B)$. Averaging~\eqref{eq:ind-claim} at $s_0$ and $s_1$ and applying
\eqref{eq:cert-step} yields
\begin{align*}
  S\,\bar{F}_{n+1}(A,B,x,y)+K
  &\;\ge\;S\,\frac{c_v+c_h}{2}+R\,n+\frac{S\,d^v_1+u(s_0)+u(s_1)}{2}\\
  &\;\ge\;S\,\frac{c_v+c_h}{2}+R(n+1)+u(s).
\end{align*}

\emph{Averaging over start states.} Let $m\ge n+w$ and draw $(U,V)$ uniformly from
$\bits^m\times\bits^m$, decomposed into independent uniform blocks $U=xU'U''$ and $V=yV'V''$
with $|x|=|y|=w$, $|U'|=|V'|=n$, and $|U''|=|V''|=m-n-w\ge0$. Every start state
$s_{x,y}=(x,y,0^w,0^w)$ lies in $\mathcal{M}$, is valid for $(0,0;\varepsilon,\varepsilon)$,
and obeys $u(s_{x,y})\ge0$, so~\eqref{eq:ind-claim} gives
$Rn\le S\,\bar{F}_n(\varepsilon,\varepsilon,x,y)+K$ for each $(x,y)\in\bits^w\times\bits^w$.
Since every split $i+j=n$ satisfies $i,j\le n$, we have $x\,\pre{U'}{i}=\pre{U}{w+i}$ and
$y\,\pre{V'}{j}=\pre{V}{w+j}$ with $(w+i)+(w+j)=n+2w$, so
\[
  \max_{i+j=n}\lcs\bigl(x\,\pre{U'}{i},\;y\,\pre{V'}{j}\bigr)
  \;\le\;\max_{i'+j'=n+2w}\lcs(\pre{U}{i'},\pre{V}{j'}).
\]
Taking expectations over $(U,V)$ and multiplying by $4^m$ gives~\eqref{eq:main-sum}. Setting
$m=n+2w$ (so every $i',j'\le m$) gives $\E[D_{n+2w}]\ge(R/S)\,n-K/S$, and
\cref{cor:diag-gamma} yields $\gamma\ge 2R/S$.
\end{proof}

\subsection{Completeness}

Restricting the automaton to a corner of finite width $2w$ costs nothing in the limit: as
$w$ grows, the bounds proved by corner certificates approach the true constant $\gamma$.

\begin{theorem}[Completeness]\label{thm:complete}
For every $w\ge1$ and every $\varepsilon>0$, there exists a corner certificate of half-width
$w$ with $2R/S\ge\E[L_w]/w-\varepsilon$. Consequently,
\[
  \sup\Bigl\{\frac{2R}{S} : (S,R,K,\mathcal{M},u)\text{ is a corner certificate of some half-width }w\ge1\Bigr\}=\gamma.
\]
\end{theorem}

\paragraph{Idea of the proof.}
A schedule that alternates $w$ \mv{down} moves with $w$ \mv{right} moves computes, on every
$2w$-step cycle, the LCS of two fresh $w$-bit blocks; because each match is banked along both
legs, its half-step rewards $r_\alpha(s)/2$ sum to at least $\E[L_w]$ per $2w$ steps in
expectation from any starting state (up to a one-time boundary loss of at most $w$). This
schedule is not yet a certificate, because its moves depend on a step clock modulo $2w$ rather
than on the corner state alone. To remove the clock without appealing to external ergodic
theory, fix a discount factor $\beta\in(0,1)$ close to~$1$ and let
$V_\beta:\mathcal{S}_w\to[0,\infty)$ be the fixed point of discounted value iteration started
from~$0$ on $\mathcal{S}_w=\bits^{4w}$, which \cref{app:complete} shows satisfies
\begin{equation}\label{eq:bellman-disc}
  V_\beta(s)
  =\max_{\alpha\in\{\mv{down},\mv{right}\}}
    \Bigl(\frac{r_\alpha(s)}{2}+\frac{\beta}{2}\bigl(V_\beta(\delta_\alpha(s,0))+V_\beta(\delta_\alpha(s,1))\bigr)\Bigr).
\end{equation}
Writing $m_\beta:=\min_{z\in\mathcal{S}_w}V_\beta(z)$, $g_\beta:=(1-\beta)m_\beta$, and
$h_\beta(s):=V_\beta(s)-m_\beta\ge0$, replacing $\beta V_\beta(s_b)$ in~\eqref{eq:bellman-disc}
by $V_\beta(s_b)-(1-\beta)V_\beta(s_b)\le V_\beta(s_b)-g_\beta$ turns~\eqref{eq:bellman-disc}
directly into the undiscounted certificate inequality
$h_\beta(s)+g_\beta\le\frac12 r_\alpha(s)+\frac12(h_\beta(s_0)+h_\beta(s_1))$ at a maximizing
move $\alpha(s)$. Comparing $V_\beta$ at a minimizing state against $M$ cycles of the
alternating schedule shows that $g_\beta$ approaches $\E[L_w]/(2w)$ as $M\to\infty$ with
$\beta\uparrow 1$ chosen so that $\beta^{2Mw}\to 1$, and rounding $S h_\beta$ and $S g_\beta$
to integers produces the certificate (\cref{app:complete}).

\subsection{Eager contraction}\label{sec:eager}

Call a state \emph{balanced} if its two arms have the same height ($s_v=s_h$), and write
$\mathcal{B}_w\subseteq\bits^{4w}$ for the set of balanced states. Every start state
$(x,y,0^w,0^w)$ is balanced. A move from $s\in\mathcal{B}_w$ with reward $0$ adds the same
carry $\kappa$ to both arms, which therefore stay balanced. A move with reward $1$ leaves
the opposite arm taller by $1$. That arm then contains at least one $1$-bit, so advancing
it repeatedly must eventually pop a $1$-bit off its front, and this restores balance within
at most $w$ steps.

Concretely, for a \mv{down} move from $s\in\mathcal{B}_w$ on fresh bit $b\in\bits$ (a
\mv{right} move is the mirror image):
\begin{itemize}[leftmargin=2em]
\item If $d^v_1=0$, then $s_h'-s_v'=0$, so the child $s^{(b)}$ is already balanced (forced
chain length $\lambda_b:=0$, single leaf $\{s^{(b)}\}$).
\item If $d^v_1=1$, then $s_h'-s_v'=1$ (so $s_h'\ge1$). Letting
$\lambda_b:=\ctz(d^{h,(b)})+1\in\{1,\dots,w\}$ be the $1$-based position of the first $1$-bit of
$d^{h,(b)}$, we immediately force $\lambda_b$ consecutive \mv{right} moves: the first $\lambda_b-1$ steps
pop $0$-bits (reward $0$, keeping $s_h-s_v=1$) and step $\lambda_b$ pops the $1$-bit (reward $1$,
restoring $s_h=s_v$). Branching over the $2^{\lambda_b}$ fresh bit sequences yields a multiset
$\mathcal{L}_{\mv{down}}(s,b)$ of $2^{\lambda_b}$ balanced leaves in $\mathcal{B}_w$.
\end{itemize}

A macro-move $\alpha\in\{\mv{down},\mv{right}\}$ from $s\in\mathcal{B}_w$ with initial reward
$r_\alpha\in\bits$ and branch lengths $\lambda_0,\lambda_1\in\{0,\dots,w\}$ takes $1+\frac{\lambda_0+\lambda_1}{2}$
elementary steps in expectation and earns $2r_\alpha$ in $(c_v+c_h)$-units ($r_\alpha$ on the
initial move plus $r_\alpha$ at the end of the forced chain), i.e.\ $r_\alpha S$ after the
$\tfrac12$ scaling. Its contracted Bellman inequality is therefore
\begin{equation}\label{eq:eager-prob}
  U(s)+\Bigl(1+\frac{\lambda_0+\lambda_1}{2}\Bigr)R
  \;\le\;r_\alpha S
    +\frac12\cdot\frac{1}{2^{\lambda_0}}\!\sum_{\ell\in\mathcal{L}_\alpha(s,0)}\!U(\ell)
    +\frac12\cdot\frac{1}{2^{\lambda_1}}\!\sum_{\ell\in\mathcal{L}_\alpha(s,1)}\!U(\ell),
\end{equation}
or, after multiplying by $2^{w+1}$ to clear every denominator,
\begin{equation}\label{eq:eager-ineq}
\begin{split}
  2^{w+1}U(s)+(2+\lambda_0+\lambda_1)\,2^w R
  \;\le\;{}&2^{w+1}r_\alpha S\\
    &+2^{w-\lambda_0}\!\sum_{\ell\in\mathcal{L}_\alpha(s,0)}\!U(\ell)
    +2^{w-\lambda_1}\!\sum_{\ell\in\mathcal{L}_\alpha(s,1)}\!U(\ell).
\end{split}
\end{equation}

\begin{lemma}[Eager contraction soundness]\label[lemma]{lem:eager}
Let $\mathcal{M}_{\mathrm{bal}}\subseteq\mathcal{B}_w$ contain all start states
$(x,y,0^w,0^w)$, and suppose $U:\mathcal{M}_{\mathrm{bal}}\to\mathbb{Z}$ and integers
$S>0$, $R\ge0$ satisfy: every $s\in\mathcal{M}_{\mathrm{bal}}$ has a macro-move
$\alpha\in\{\mv{down},\mv{right}\}$ whose leaves
$\mathcal{L}_\alpha(s,0)\cup\mathcal{L}_\alpha(s,1)$ all lie in $\mathcal{M}_{\mathrm{bal}}$
and satisfy~\eqref{eq:eager-ineq}. Then there exists a full single-step corner certificate
$(\tilde{S},\tilde{R},\tilde{K},\tilde{\mathcal{M}},\tilde{u})$ of half-width $w$ with
$\tilde{S}=2^w S$ and $\tilde{R}=2^w R$; in particular, $\gamma\ge 2R/S$.
\end{lemma}

\begin{proof}
Let $\tilde{\mathcal{M}}$ be $\mathcal{M}_{\mathrm{bal}}$ together with all intermediate
unbalanced states $z$ visited along the chosen forced chains; each such $z$ has $|s_h-s_v|=1$,
a unique forced move direction, and a deterministic remaining chain length
$r(z)\in\{1,\dots,w\}$ to its $2^{r(z)}$ balanced leaves
$\mathcal{L}(z)\subseteq\mathcal{M}_{\mathrm{bal}}$. Set $\tilde{S}=2^w S$ and
$\tilde{R}=2^w R$. Put $\hat{u}(s):=2^w U(s)$ on $\mathcal{M}_{\mathrm{bal}}$, and give each
intermediate state $z$ the value at which its forced chain breaks even: the expected value
of its leaves, plus the reward $1$ collected at the end of the chain, minus $r(z)$ steps of
drift $\tilde{R}$:
\[
  \hat{u}(z):=2^{w-r(z)}\!\sum_{\ell\in\mathcal{L}(z)}U(\ell)+2^{w-1}S-r(z)\,2^w R.
\]
By construction,~\eqref{eq:cert-step} holds \emph{with equality} at every intermediate state
$z$: when $r(z)=1$ (forced reward $1$, balanced children $\ell_0,\ell_1$),
$2(\hat{u}(z)+\tilde{R})=\tilde{S}+\hat{u}(\ell_0)+\hat{u}(\ell_1)$; when $r(z)\ge2$ (forced
reward $0$, intermediate children $z_0,z_1$ with $r(z_b)=r(z)-1$),
$2(\hat{u}(z)+\tilde{R})=\hat{u}(z_0)+\hat{u}(z_1)$. At a balanced state
$s\in\mathcal{M}_{\mathrm{bal}}$, if $r_\alpha=0$ then $\lambda_0=\lambda_1=0$ and~\eqref{eq:eager-ineq}
is directly $2(\hat{u}(s)+\tilde{R})\le\hat{u}(s^{(0)})+\hat{u}(s^{(1)})$; if $r_\alpha=1$,
each child $s^{(b)}$ is intermediate with $r(s^{(b)})=\lambda_b$, so substituting $\hat{u}(s^{(b)})$
turns $\tilde{S}+\hat{u}(s^{(0)})+\hat{u}(s^{(1)})\ge 2(\hat{u}(s)+\tilde{R})$ into
\eqref{eq:eager-ineq}. Finally, shifting $\tilde{u}:=\hat{u}-\min_{\tilde{\mathcal{M}}}\hat{u}$
makes $\tilde{u}\ge0$ without changing any step inequality, giving a valid corner certificate
with $2\tilde{R}/\tilde{S}=2R/S$.
\end{proof}

The equivalence $s\sim\tilde{s}$ of \cref{prop:quotient} preserves arm balance, step
rewards, and which arm is taller along a forced chain. A macro-move from
$s\in\mathcal{B}_w$ and its image from $\operatorname{canon}(s)$ therefore produce the same
unordered branch lengths $\{\lambda_0,\lambda_1\}$ and the same canonical leaf multisets. So it is
enough to check~\eqref{eq:eager-ineq} on canonical balanced representatives, which is what
\code{corner\_checker} does, and this certifies all of
$\mathcal{M}_{\mathrm{bal}}=\{s\in\mathcal{B}_w:\operatorname{canon}(s)\in\mathcal{M}_{\mathrm{canon}}\}$.
At $W=16$, contraction cuts the state count by a factor of $2.36$ and changes the
certified rate by only $5.2\times10^{-8}$ (\cref{tab:corner-results}).

\section{Computation}\label{sec:computation}

Every certificate is checked independently (\cref{sec:verification}), so none of the solver
heuristics or data structures described in this section belong to the trusted base. Their
only job is to find a good potential and store it, and the difficulty is one of scale: at
width $W=24$ the fixed point has about six billion states, and it has to fit on a single
workstation with $64$\,GiB of memory (throughout, $1\,\mathrm{GiB}=2^{30}$ bytes). Our Rust
solver \code{corner-mem}~\cite{Repo} manages this with about five bytes per state and a
little over four hours on $32$ cores; \cref{tab:budget} gives the breakdown. It relies on
four standard ideas.

\paragraph{Bit-parallel row step.}
Represent $d\in\bits^w$ as a $w$-bit integer with index $1$ in the least significant bit,
and set $v=\neg d\bmod 2^w$ and $m=(t\text{ if }b=1\text{ else }\neg t)\bmod 2^w$, so that
$m$ marks the positions $j$ with $b=t_j$. The bit-parallel LCS identity of Crochemore et
al.\ and Hyyr\"o~\cite{Crochemore2001,Hyyro2004} then evaluates \cref{def:rowstep} in five
word operations:
\[
  p=v\mathbin{\&}m,\quad q=v+p,\quad
  \rho(b,t,d)=\neg\bigl(q\mid(v-p)\bigr)\bmod 2^w,\quad
  \kappa(b,t,d)=\lfloor q/2^w\rfloor.
\]
At startup the solver tests this word formula exhaustively, at small widths, against the
scalar recurrence of \cref{def:rowstep}.

\paragraph{Compact Elias--Fano state index.}
Each canonical state in $\mathcal{B}_w$ combines a $2w$-bit window pair $(x,y)$ with a
balanced arm pair $(d^v,d^h)$. There are $\binom{2w}{w}$ balanced arm pairs, and we rank
them combinatorially by arm height $s_v=s_h$. We collapse the empty window buckets and
store all reachable composite keys, in sorted order, in an Elias--Fano bit array, which
still supports rank lookups in $O(1)$ time.

\paragraph{Disk-partitioned breadth-first search.}
The reachable canonical states are too many to discover with an in-memory hash table.
Instead, \code{corner-mem} runs breadth-first search (BFS) across bucket partitions on local
NVMe storage. It sorts and merges each frontier level in parallel, and switches to a
read-only streaming scan once the late levels generate few new states.

\paragraph{24-bit affine potentials and exact certification.}
State potentials grow roughly linearly with the arm height $s_v\in\{0,\dots,w\}$. After we
subtract an offset $\mathrm{off}_{s_v}$ that depends only on the height, the residual is
small enough to store as a $24$-bit integer $u_{\mathrm{raw}}(s)$, and the potential is
reconstructed as $U(s)=\mathrm{off}_{s_v}+\theta\cdot u_{\mathrm{raw}}(s)$, with a step
$\theta\approx 200$ at $S=2^{30}$. Multithreaded Gauss--Seidel sweeps of value iteration
refine the quantized potentials. A deterministic, read-only pass in $64$-bit arithmetic
then computes the largest integer $R$ for which~\eqref{eq:eager-ineq} holds at every state.
The smaller single-step instances that are checked in Lean ($W=8,12,16$) come from a
separate standalone solver, \code{single\_step\_solver.cpp}, which works directly on
canonical states with $|s_v-s_h|\le1$.

\section{Verification}\label{sec:verification}

\subsection{Lean~4 formalization and kernel-checked certificates}\label{sec:lean}

Our formalization~\cite{Repo} targets Lean~4.36.0~\cite{Lean4} and uses only the core
library, without Mathlib. It has three tracks: single-step binary certificates, contracted
certificates, and $k$-ary certificates. Two goals pull in different directions here. The
mathematical specification should be easy to read, and large certificates should be fast
for the kernel to check. Every track therefore has two layers, a short soundness proof
stated over lists and an executable checker over bit vectors that is proved equivalent to
it.

For single-step binary certificates, \code{CornerAutomaton/Sound.lean}
formalizes \cref{def:state,def:rowstep,def:moves,lem:row-valid,thm:move-sound,prop:sym,def:cert,thm:corner-main}
and ends with the finite bound:
\begin{lstlisting}
theorem CornerCert.lower {S R K : Nat} {mem u}
    (h : CornerCert S R K mem u) (w : Nat)
    (hstart : ∀ x y, x.length = w → y.length = w →
      mem x y (List.replicate w 0) (List.replicate w 0))
    (n m : Nat) (hm : n + w ≤ m) :
    2 ^ (2 * m) * (R * n) ≤
      S * (sumStr 2 m fun X => sumStr 2 m fun Y =>
            diagMax (n + 2 * w) fun i j =>
              lcs (X.take i) (Y.take j))
        + 2 ^ (2 * m) * K
\end{lstlisting}
Here \code{sumStr 2 m f} sums \code{f} over $\bits^m$ and \code{diagMax r f} is
$\max_{i+j=r}f(i,j)$.

Lean~4's core library has no real numbers and no exponential function, so McDiarmid's
inequality, on which \cref{prop:diag-limit} relies, is not available there. In its place we
use an elementary fourth-moment bound over the integers
(\code{RowAutomaton/\allowbreak DiagLimit.lean} for $k=2$, generalized to arbitrary
$k\ge1$ in \code{CornerAutomaton/\allowbreak KaryDiagLimit.lean}). For uniform random
strings over a $k$-letter alphabet $\Sigma_k=\{0,\dots,k-1\}$, write
$\mathrm{total}_k(m):=k^{2m}\E[L_{m,k}]$ and $\mathrm{diagTotal}_k(n):=k^{2n}\E[D_{n,k}]$
for the unnormalized LCS and diagonal-maximum sums.

\begin{proposition}[Rational fourth-moment bridge]\label[proposition]{prop:rational-limit}
Let $k\ge1$ and $n\ge0$, and assume $\mathrm{total}_k(n)\le 2\,\mathrm{diagTotal}_k(n)$.
Then
\begin{equation}\label{eq:rational-fourth}
  \bigl(2\,\mathrm{diagTotal}_k(n)-\mathrm{total}_k(n)\bigr)^4
  \;\le\; C_k\,n^3\,k^{8n},
\end{equation}
where $C_2=3$ and $C_k=64$ for arbitrary $k\ge1$. Consequently, if
$k^{2n}(R n)\le 2S\,\mathrm{diagTotal}_k(n)+k^{2n} C'$ for all $n$ (or for $k=2$,
$4^n(R n)\le S\,\mathrm{diagTotal}_2(n)+4^n C'$), then for every rational $p/q$ strictly
below the corresponding rate ($R/S$, or $2R/S$ for $k=2$) there exists $N$ such that
$p\,k^{2m}m\le q\,\mathrm{total}_k(m)$ for all $m\ge N$.
\end{proposition}

The proof has two parts. A fourth-moment bound for a Doob martingale, combined with
H\"older's inequality, gives~\eqref{eq:rational-fourth}. Superadditivity and monotonicity
of $\mathrm{total}_k$ then carry the resulting estimate from one large block length to all
large $m$. \Cref{app:bridge} sketches both parts; the complete argument is the Lean proof.

\code{CornerCert.lower} and \cref{prop:rational-limit} together yield the general theorem
\code{CornerCert.\allowbreak asymptotic\_total\_lower}.

The executable checker lives in \code{CornerAutomaton/Fast.lean}. It
stores potentials in a binary trie whose leaves are bit-packed \code{Nat} values with $32$
entries each, and it folds Klein-4 symmetry and two-sided leading-ones erasure directly
into lookup. (To avoid kernel blowup it uses arithmetic bit-masks rather than
\code{Nat.xor}, and pre-reduced \code{Nat} literals.) The width-$16$ certificate \code{C16},
with about $5.5$ million states, is split into a few thousand chunks. Every chunk is
discharged by \code{decide +kernel}, never by \code{native\_decide}. The full check takes
about an hour on $32$ cores (\cref{app:data} has the details) and proves both the finite
bound \code{C16.lower\_bound} and its asymptotic corollary:
\begin{lstlisting}
theorem Stats.Sequences.C16.asymptotic_lower {p q : Nat}
    (hq : 0 < q) (hlt : p * 16777216 < 2 * 6662927 * q) :
    ∃ N, ∀ m, N ≤ m → p * 2 ^ (2 * m) * m ≤ q * total 2 m
\end{lstlisting}
Together with $\gamma=\lim_{m\to\infty}\E[L_m]/m$~\cite{ChvatalSankoff1975}, this proves
\cref{thm:main-kernel}. Two smaller single-step certificates are checked directly in the
repository: \code{C8} in the default \code{Stats} target and \code{C12} in
\code{StatsCertificates} (\cref{tab:corner-results}).

The two extensions behind our larger computer-assisted bounds are formalized in the same
way, again using only the core library:
\begin{itemize}[leftmargin=2em]
\item \emph{Contracted certificates (\cref{lem:eager}).} \code{Eager.lean} and
\code{EagerFast.lean} formalize eager contraction in pure \code{Nat} arithmetic and
kernel-check the contracted certificates \code{E8}, \code{E12}, and \code{E16} exported from
\code{corner-mem} (\cref{tab:corner-results}). \code{E16} checks nearly twice as fast as the
single-step \code{C16}.
\item \emph{$k$-ary certificates (\cref{prop:kary}).} \code{KarySound.lean},
\code{KaryFast.lean}, and \code{KaryDiag\allowbreak Limit.lean} formalize $k$-ary soundness,
invariance under $S_k\times\mathbb{Z}_2$ and two-sided leading-ones erasure, and the $k$-ary
limit bridge. They kernel-check \code{K3W6} ($k=3$, $548$ states, $0.660694122$) and
\code{K4W6} ($k=4$, $751$ states, $0.586890220$).
\end{itemize}
For every theorem in all three tracks, \code{\#print axioms} reports only Lean's three
standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Independent exact verifier}\label{sec:checker}

The contracted certificates at $W=16,18,20,22,24$ are verified independently of
\code{corner-mem} by a standalone C++17 program, \code{checker/corner\_checker.cpp}, which shares no
code with the Rust solver. It memory-maps the \code{.ecert} file
read-only, so it needs negligible memory of its own, and checks four things:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item the file is well formed: the header and file-size bounds hold, the raw and dense
bucket tables are exact inverse bijections, the bucket offsets partition $[0,n)$ into
contiguous ranges, and the Elias--Fano bit counts and select checkpoints are consistent;
\item every canonical start state $\operatorname{canon}(x,y,0^w,0^w)$ is present;
\item across all $n$ states, the state codes within each bucket are strictly increasing,
and every state is balanced ($s_v=s_h$) and strictly canonical under Klein-4 and two-sided
leading-ones erasure;
\item every stored state has a macro-move $\alpha\in\{\mv{down},\mv{right}\}$ whose leaves
all lie in the certificate and satisfy~\eqref{eq:eager-ineq} in exact $128$-bit integer
arithmetic. For this check the verifier evaluates \cref{def:rowstep} by a direct scalar
loop, not by the bit-parallel formula, and expands forced chains explicitly. By
\cref{prop:quotient} the conclusion lifts to all of $\mathcal{M}_{\mathrm{bal}}$.
\end{enumerate}
The verifier itself is tested as well. A script, \code{test\_checker.sh}, compiles it under
address and undefined-behavior sanitizers and confirms that it accepts valid certificates
and rejects tampered ones: an incremented $R$, corrupted potentials, forged bucket or
Elias--Fano directories, a negative $R$, and $128$-bit wraparound. Exporting \code{w16} to
Lean~4 (\code{E16}) provides an end-to-end cross-check against the Lean kernel.
\code{corner\_checker} verified all five contracted certificates at the exact $R$ reported
by \code{corner-mem}; on $32$ threads even the largest takes under five minutes
(\cref{tab:corner-results}).

\section{Results and comparison}\label{sec:results}

\Cref{tab:corner-results} reports our certified binary bounds. Every decimal rate $2R/S$ is
truncated, not rounded. \Cref{thm:main-checker} corresponds to the last row of the table:
\code{corner\_checker} accepts \code{w24.ecert}, and
\cref{prop:quotient,lem:eager,thm:corner-main,prop:diag-limit} turn a verified certificate
into the bound $\gamma\ge 2R/S$. (The rows \code{w16} and \code{E16} use the same contracted
graph at two different scales $S$; see \cref{tab:params}.)

\begin{table}[t]\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\makebox[\textwidth][c]{%
\begin{tabular}{@{}rlrlllll@{}}\toprule
$W$ & Variant & States & Growth & Bound $2R/S$ & Gain & Solve time / RAM & Check time\\\midrule
\multicolumn{8}{@{}l}{\emph{Checked in the Lean~4 kernel}}\\
 8 & single (\code{C8})  & 1{,}573 & & 0.776735305 & & & 2.0\,s\\
 8 & eager (\code{E8})   & 717 & & 0.776737213 & & & 2.0\,s\\
12 & single (\code{C12}) & 96{,}819 & & 0.788414478 & & & 28.7\,s\\
12 & eager (\code{E12})  & 41{,}590 & & 0.788414001 & & & 73\,s\\
16 & eager (\code{E16})  & 2{,}343{,}562 & & 0.794282674 & & & 34.5\,min\\
16 & single (\code{C16}) & 5{,}524{,}553 & & \textbf{0.794282793} & & & 63.6\,min\\\midrule
\multicolumn{8}{@{}l}{\emph{Checked by the independent C++ verifier}}\\
16 & eager (\code{w16}) & 2{,}343{,}562 & & 0.794282741 & & 4.9\,s / 0.06\,GiB & 0.1\,s\\
18 & eager (\code{w18}) & 17{,}155{,}784 & $\times7.32$ & 0.796247605 & $+0.001965$ & 16\,s / 0.31\,GiB & 0.6\,s\\
20 & eager (\code{w20}) & 123{,}321{,}343 & $\times7.19$ & 0.797824800 & $+0.001577$ & 2.9\,min / 0.81\,GiB & 4.0\,s\\
22 & eager (\code{w22}) & 871{,}104{,}657 & $\times7.06$ & 0.799118507 & $+0.001294$ & 23.2\,min / 5.99\,GiB & 31.8\,s\\
24 & eager (\code{w24}) & 6{,}051{,}259{,}926 & $\times6.95$ & \textbf{0.800198854} & $+0.001080$ & 4.18\,h / 29.04\,GiB & 266\,s\\\bottomrule
\end{tabular}}
\caption{Binary balanced corner-automaton certificates. Bounds are truncated, not rounded.
For the Lean-checked instances, both \code{lower\_bound} and \code{asymptotic\_lower} are
kernel-checked, and the check time is that of the kernel. For the C++-checked eager
instances, solve time and peak resident set size (RSS) are for \code{corner-mem} on $32$
cores, and check time is for the independent \code{corner\_checker}; Growth and Gain
compare the state count and the bound with the row above. The parameters $S$, $R$, $K$ of
every certificate are listed in \cref{tab:params}.}\label{tab:corner-results}
\end{table}

\paragraph{Comparison with prior window-pair methods.}
\Cref{tab:comparison} sets the balanced corner automaton beside the window-pair automata of
Lueker~\cite{Lueker2009} and Heineman et al.~\cite{Heineman2024}. At a given accuracy,
carrying an L-shaped dynamic-programming frontier cuts state counts by orders of magnitude:
\code{C12}, with $9.68\times10^4$ states, already exceeds Lueker's window-pair bound at
$\ell=15$ using roughly $1{,}850$ times fewer states; and width-$16$ corners ($5.52\times10^6$
single-step states, $2.34\times10^6$ contracted) surpass the previous record $0.7927$ of
Heineman et al.~\cite{Heineman2024} (raw window-pair space $4^{21}$) while remaining small
enough for pure Lean~4 kernel checking.

\begin{table}[t]\centering\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llrll@{}}\toprule
Method & Instance & Stored states & Bound (trunc.) & Verification\\\midrule
Lueker window pairs~\cite{Lueker2009} & $\ell=15$ & $1.79\times10^8$ & 0.788071 & fixed-point solver\\
Lueker window pairs~\cite{Heineman2024} & $\ell=21$ & $4^{21}$ (raw) & 0.792665992 & solver\\\midrule
Balanced corner & $W=12$ (\code{C12}) & $9.68\times10^4$ & 0.788414478 & Lean~4 kernel (+ limit)\\
Balanced corner & $W=16$ (\code{C16}) & $5.52\times10^6$ & 0.794282793 & Lean~4 kernel (+ limit)\\
Balanced corner & $W=20$ (eager) & $1.23\times10^8$ & 0.797824800 & C++ checker\\
Balanced corner & $W=24$ (eager) & $6.05\times10^9$ & 0.800198854 & C++ checker\\\bottomrule
\end{tabular}
\caption{Comparison of certified binary lower-bound methods by stored state count and
achieved bound. The balanced-corner rows are from this paper.}\label{tab:comparison}
\end{table}

\paragraph{Empirical scaling.}
Each increase of $W$ by $2$ multiplies the contracted state count by about $7$ (the Growth
column of \cref{tab:corner-results}). Per unit of $W$ that is a factor
falling slowly from $2.71$ to $2.64$, or about $2.67$ on average, compared with $4$ for
window pairs. Write
$\beta_W$ for the certified rate $2R/S$ at width $W$. The increments
$\Delta_W=\beta_W-\beta_{W-2}$ (the Gain column) decay smoothly. If the loss from a finite window behaves like $c/W$, so that
$\beta_W\approx\gamma-c/W$, then $\Delta_W\approx 2c/(W-1)^2$. The data fit this well, with
$(W-1)^2\Delta_W/2\approx 0.285$ nearly constant. A heuristic extrapolation then gives
$\beta_{24}+0.286/24\approx 0.8121$, in close agreement with Monte Carlo estimates of
$\gamma\approx 0.8122$.

\section{Extension to larger alphabets (\texorpdfstring{$k=3,4$}{k = 3, 4})}\label{sec:kary}

Nothing in the corner construction is special to two letters. Let
$\Sigma_k=\{0,\dots,k-1\}$ be a finite alphabet with $k\ge2$, and let
$\gamma_k:=\lim_{n\to\infty}\E[L_{n,k}]/n$ be its Chv\'atal--Sankoff constant, where
$L_{n,k}$ is the LCS length of two independent uniform strings in $\Sigma_k^n$. Appending
one letter still changes $\lcs$ by $0$ or $1$, so the arms $d^v,d^h\in\bits^w$ remain
binary. Only the windows $x,y\in\Sigma_k^w$ and the fresh letter $b\in\Sigma_k$ now range
over $k$ symbols, and
\cref{lem:lcs-basic,lem:rect,prop:diag-limit,lem:row-valid,thm:move-sound} carry over
verbatim.

The symmetry group grows. Bit complement ($S_2$) generalizes to the full symmetric group
$S_k$ of alphabet permutations, giving $S_k\times\mathbb{Z}_2$ symmetry of order
$2\cdot k!$ ($12$ for $k=3$, $48$ for $k=4$), and two-sided leading-ones erasure works as
before. To define a canonical representative $\operatorname{canon}_k(s)$, we relabel the
live letters by order of first appearance, zero the dead positions ($i\le\ell(d^v)$,
$j\le\ell(d^h)$), and take the smaller of the unswapped and arm-swapped tuples.
\Cref{prop:quotient} applies to $\operatorname{canon}_k$ in the same way.

\begin{proposition}[$k$-ary corner certificates]\label[proposition]{prop:kary}
Let $k\ge2$, $w\ge1$, $S>0$, $R,K\ge0$, let $\mathcal{M}\subseteq\Sigma_k^{2w}\times\bits^{2w}$
contain all start states $(x,y,0^w,0^w)$, and let $u:\mathcal{M}\to\{0,\dots,K\}$ satisfy:
for every $s=(x,y,d^v,d^h)\in\mathcal{M}$, at least one move
$\alpha\in\{\mv{down},\mv{right}\}$ has $\delta_\alpha(s,b)\in\mathcal{M}$ for all
$b\in\Sigma_k$ and
\begin{equation}\label{eq:kary-step}
  k\bigl(u(s)+R\bigr)\;\le\;k\,S\,r_\alpha+\sum_{b=0}^{k-1}u\bigl(\delta_\alpha(s,b)\bigr).
\end{equation}
Then for all $n\ge0$ and $m\ge n+w$,
\[
  k^{2m}Rn\;\le\;2S\sum_{X,Y\in\Sigma_k^m}\max_{i+j=n+2w}\lcs(\pre{X}{i},\pre{Y}{j})+k^{2m}K,
\]
and hence $\gamma_k\ge R/S$.
\end{proposition}

\begin{proof}
Let $\bar{F}_n(A,B,x,y)$ be the expectation of $\max_{i+j=n}\lcs(Ax\,\pre{X}{i},By\,\pre{Y}{j})$
for independent i.i.d.\ uniform sequences $X,Y$ over $\Sigma_k$. Inducting on $n\ge0$ just as
in \cref{thm:corner-main}---averaging over the $k$ uniform values of $b\in\Sigma_k$ and using
\eqref{eq:kary-step} divided by $k$---gives
$S(c_v+c_h)+Rn+u(s)\le 2S\,\bar{F}_n(A,B,x,y)+K$ for every valid state $s\in\mathcal{M}$.
Evaluating at $(x,y,0^w,0^w)$, averaging over uniform $(U,V)\in\Sigma_k^m\times\Sigma_k^m$
($m\ge n+w$), and multiplying by $k^{2m}$ proves the displayed bound. Taking $m=n+2w$ gives
$\E[D_{n+2w}]\ge\frac{R}{2S}n-\frac{K}{2S}$, so $\gamma_k\ge 2\cdot\frac{R}{2S}=R/S$ by
\cref{cor:diag-gamma}.
\end{proof}

The two kinds of certificate are normalized differently. In the binary
inequality~\eqref{eq:cert-step} a reward counts with weight $S/2$, and the certified bound
is $2R/S$. In~\eqref{eq:kary-step} it counts with weight $S$, which absorbs the factor of
$2$ into $R$, so the certified bound is $R/S$. We keep both conventions because they are
the ones that the certificate files and the two verifiers use.

\paragraph{Solver and independent verifier.}
For $k\ge3$ eager contraction is less attractive, because contracting a forced chain of
length $\lambda\le w$ would branch into $k^\lambda$ leaves. Our Rust solver
\code{corner-kary}~\cite{Repo} instead works directly on the single-step band
$s_h-s_v\in\{0,1\}$, forcing \mv{right} whenever $s_h=s_v+1$. This keeps the branching
factor equal to $k$, and the solver emits one-step certificates
satisfying~\eqref{eq:kary-step}. Three details differ from the binary solver. Window
letters are stored in two $w$-bit planes, so that equality masks feed into the same
five-operation bit-parallel update. States are bucketed by arm pair, so that only live letters
are compressed into per-bucket Elias--Fano arrays. And the Gauss--Seidel sweeps are damped, with factor $0.75$, to suppress an
oscillation of period $2$.

A second standalone C++17 verifier, \code{checker/corner\_kary\_checker.cpp},
checks the resulting certificates. It shares no code with \code{corner-kary}. It
memory-maps each \code{.kcert} file read-only and checks the header
and section bounds, strict sorting, start-state completeness, strict
$(S_k\times\mathbb{Z}_2)$-canonicality, the bounds $0\le u(s)\le K$, and
inequality~\eqref{eq:kary-step}, the last in exact $128$-bit integer arithmetic using scalar
dynamic programming and binary search. Its test suite (\code{test\_kary\_checker.sh}), run
under sanitizers, confirms that it rejects an incremented $R$, a decremented $K$, corrupted
potentials, a negative $R$, and an out-of-range $w$.

\begin{theorem}[computer-assisted, independently verified; $k=3,4$]\label{thm:main-kary}
\[
  \gamma_3\ge\frac{746{,}843{,}079}{2^{30}}=0.695551819\ldots,
  \qquad
  \gamma_4\ge\frac{671{,}754{,}434}{2^{30}}=0.625620068\ldots;
\]
in particular, $\gamma_3>0.695551819$ and $\gamma_4>0.625620068$.
\end{theorem}

\noindent \Cref{thm:main-kary} follows from \cref{prop:quotient,prop:kary,prop:diag-limit}
once \code{corner\_kary\_checker} has verified the certificates \code{k3w8.kcert} and
\code{k4w7.kcert}. \Cref{tab:kary-results} puts these bounds in context.\footnote{In 2026,
L.~Jack also contributed bounds $0.686509$ ($k=3$) and $0.617356$ ($k=4$) to the online
\emph{Optimization Problems} leaderboard~\cite{Jack2026}; our $W=12$ certificates already
exceed both, and $W=16$ ($k=3$) and $W=14$ ($k=4$) improve them by $+0.0090$ and
$+0.0083$.} Already at $W=12$, with under $0.35$\,GiB of RAM, the corner automaton exceeds
the previous published records of Rosenfeld~\cite{Rosenfeld2024} ($k=3$, obtained with
$114$\,GB) and Heineman et al.~\cite{Heineman2024} ($k=4$). At $W=16$ for $k=3$ and $W=14$
for $k=4$ it improves both records by $0.0113$, in under $4.1$\,GiB of RAM.

\begin{table}[t]\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlrlll@{}}\toprule
$k$ & Source / width $W$ & States & Bound (trunc.) & Solve time / RAM & Check time\\\midrule
3 & Kiwi--Soto~\cite{KiwiSoto2009} & --- & 0.671697 & --- & ---\\
3 & Heineman et al.~\cite{Heineman2024} & $\ell=9$ & 0.682218 & --- & ---\\
3 & Rosenfeld~\cite{Rosenfeld2024} & $h=10$ & 0.68422 & 2.7\,h / 114\,GB & ---\\
3 & Corner $W=10$ & 130{,}350 & 0.682855794 & 2.6\,s / 0.01\,GiB & 0.01\,s\\
3 & Corner $W=12$ & 1{,}951{,}219 & 0.687867575 & 27\,s / 0.07\,GiB & 0.07\,s\\
3 & Corner $W=14$ & 28{,}694{,}563 & 0.692496561 & 5.2\,min / 0.80\,GiB & 0.79\,s\\
3 & Corner $W=16$ & 415{,}473{,}337 & \textbf{0.695551819} & 40.7\,min / 4.01\,GiB & 8.67\,s\\\midrule
4 & Kiwi--Soto~\cite{KiwiSoto2009} & --- & 0.599248 & --- & ---\\
4 & Heineman et al.~\cite{Heineman2024} & $\ell=8$ & 0.614333 & --- & ---\\
4 & Corner $W=10$ & 435{,}473 & 0.614310855 & 8.3\,s / 0.04\,GiB & 0.06\,s\\
4 & Corner $W=12$ & 10{,}705{,}767 & 0.620914294 & 2.4\,min / 0.32\,GiB & 0.75\,s\\
4 & Corner $W=14$ & 260{,}436{,}573 & \textbf{0.625620068} & 35.5\,min / 3.17\,GiB & 15.3\,s\\\bottomrule
\end{tabular}
\caption{Proved lower bounds for ternary ($k=3$) and quaternary ($k=4$) alphabets. All
balanced-corner entries are single-step certificates ($s_h-s_v\in\{0,1\}$) verified in exact
$128$-bit arithmetic by \code{corner\_kary\_checker}, whose running time is the check time
shown. Their parameters $R$ and $K$ are listed in \cref{tab:params}.}\label{tab:kary-results}
\end{table}

\section{Discussion and data availability}\label{sec:discussion}

\paragraph{Use of AI tools.}
Large language model coding agents (Claude and Gemini/Antigravity), working under human
direction, assisted in exploring candidate automaton designs, in implementing the Rust/C++
solvers and standalone verifiers, in developing the Lean~4 formalization and verification
scripts, and in editing and drafting portions of this manuscript. The author reviewed and
edited the content and takes full responsibility for it. No bound in this paper rests on
trusting the output of these agents or of the solvers. As explained in \cref{sec:intro},
\cref{thm:main-kernel} rests on the Lean~4 kernel and the classical limit, and
\cref{thm:main-checker,thm:main-kary} rest on the two standalone verifiers. The verifiers
were written with AI assistance like the rest of the code. To keep that trust small, each
is short (a few hundred lines; \cref{app:data}), shares no code with the solvers, and is
tested against tampered certificates (\cref{sec:checker,sec:kary}); the binary verifier is
also cross-checked against the Lean kernel at width $16$. Every proof in the paper is
self-contained and short enough to be verified directly by a human reader.

\paragraph{Open directions.}
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Closing the remaining formal gaps.} Connecting \code{asymptotic\_total\_lower}
to a real-number definition of $\gamma_k$ (as in~\cite{Tomar2026}) would yield end-to-end
Lean~4 theorems on $\gamma_k\in\mathbb{R}$, and scaling \code{EagerFast.lean} to contracted
$W=18$ (about $17$ million states) or larger $k$-ary widths would push the
kernel-checked records further.
\item \emph{Larger alphabets and multiple strings.} First-appearance canonicalization caps
the number of distinct symbols in a length-$2w$ window pair at $\min(k,2w)$, so extending
\code{corner-kary} to $k\ge5$ (or to $k=3,W=18$ and $k=4,W=16$, each near $6\times10^9$
states) is straightforward. Extending dynamic-programming frontiers to three or more
strings~\cite{KiwiSoto2009} is harder, because the boundary of a three-dimensional corner
consists of three $w\times w$ faces, with $O(w^2)$ entries rather than $O(w)$.
\item \emph{Analytic policies.} Inspecting the optimal policies encoded by the width-$24$
potential may suggest human-readable steering rules with provable lower bounds or guide
tighter state-space abstractions.
\end{enumerate}

\section*{Data availability}
The Lean~4 formalization, Rust/C++ solvers, standalone C++17 verifiers, sanitizer test
suites, certificate generators, and step-by-step build instructions are archived in the
companion repository~\cite{Repo} (tagged \code{corner-automata-2026}; see
\code{scripts/corner\_automaton/README.md}). The Lean-checked certificates \code{C8}, \code{C12}, \code{E8}, \code{E12}, \code{K3W6}, and
\code{K4W6} are tracked directly in the repository, and the generated Lean modules for
\code{C16} and \code{E16} can be rebuilt from scratch using \code{gen\_lean.py} and
\code{gen\_lean\_eager.py}. The four large verified
certificate files (\code{w22.ecert}, \code{w24.ecert}, \code{k3w8.kcert}, and
\code{k4w7.kcert}) are archived on Zenodo~\cite{ZenodoCerts} at
\url{https://doi.org/10.5281/zenodo.24492459}. Because multithreaded Gauss--Seidel sweeps
are not bitwise deterministic, re-running a solver from scratch may shift stored potentials
by a few units of $R$, whereas the read-only certification passes and standalone verifiers
are deterministic. The sizes and SHA-256 digests of the archived certificate files are listed in
\cref{app:data}.

\appendix

\section{Proof of \texorpdfstring{\cref{prop:quotient}}{the canonical quotient proposition}}\label[appendix]{app:quotient}

\begin{proof}[Proof of \cref{prop:quotient}]
For~(a), fix an arm $d\in\bits^w$: if $t,\tilde{t}\in\bits^w$ agree at all live positions
$i>\ell(d)$, then so do $\bar{t}$ and $\bar{\tilde{t}}$, and zeroing positions $1,\dots,\ell(d)$
makes $\operatorname{zeroLead}_1(t,d)=\operatorname{zeroLead}_1(\tilde{t},d)$ and
$\operatorname{zeroLead}_1(\bar{t},d)=\operatorname{zeroLead}_1(\bar{\tilde{t}},d)$. Since
applying a Klein-4 element merely permutes the four Klein-4 images, $s\sim\tilde{s}$ implies
that $s$ and $\tilde{s}$ produce the exact same four post-erasure candidates, so
$\operatorname{canon}(s)=\operatorname{canon}(\tilde{s})$. Conversely,
$\operatorname{canon}(s)$ is itself one of the four post-erasure images of $s$, so
$s\sim\operatorname{canon}(s)$; if $\operatorname{canon}(s)=\operatorname{canon}(\tilde{s})$,
choosing the composed Klein-4 element between $s$ and $\tilde{s}$ shows $s\sim\tilde{s}$
(and that $\sim$ is an equivalence relation).

For~(b), the proof of \cref{prop:sym}(b) gives $N_j=T_j=j$ for all $0\le j\le\ell(d)$, so
the first $\ell(d)$ bits of $\rho(b,t,d)$ equal $1$ and $\ell(\rho(b,t,d))\ge\ell(d)$; if
$\ell(d)=r\ge1$, then $d_2=\dots=d_r=1$ gives $\ell(d'\kappa)\ge r-1$. By Klein-4 symmetry
(\cref{prop:sym}(a) and arm swap), it suffices to check a \mv{down} step when $s$ and
$\tilde{s}$ have identical arms $(d^v,d^h)$ and agree on all parent live positions
($i>\ell(d^v)$ and $j>\ell(d^h)$). Both earn $d^v_1$ and, by \cref{prop:sym}(b), share the
same child arms $\hat{d}^h=\rho(b,y,d^h)$ and $\hat{d}^v=(d^v)'\kappa(b,y,d^h)$. Every
horizontal index $j$ that is live in the child satisfies $j>\ell(\hat{d}^h)\ge\ell(d^h)$, so
$j$ was already live in the parent and $y_j=\tilde{y}_j$. On the shifted vertical window
$x'b$, position $w$ equals $b$ in both children, and every child-live index $1\le i<w$
satisfies $i>\ell(\hat{d}^v)\ge\ell(d^v)-1$, so $i+1>\ell(d^v)$ was live in the parent and
$(x'b)_i=x_{i+1}=\tilde{x}_{i+1}=(\tilde{x}'b)_i$. Thus
$\delta_{\mv{down}}(s,b)\sim\delta_{\mv{down}}(\tilde{s},b)$, and pulling back
$u_{\mathrm{canon}}$ along $\operatorname{canon}$ preserves every certificate inequality.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:complete}}{the completeness theorem}}\label[appendix]{app:complete}

\begin{proof}[Proof of \cref{thm:complete}]
Fix $w\ge1$ and $\varepsilon>0$. Write $\mathcal{S}_w:=\bits^{4w}$, and for
$s=(x,y,d^v,d^h)\in\mathcal{S}_w$ write $r_{\mv{down}}(s):=d^v_1$,
$r_{\mv{right}}(s):=d^h_1$, $s_v(s):=\sum_{r=1}^w d^v_r$, and $s_h(s):=\sum_{r=1}^w d^h_r$.

\emph{Step 1: Discounted Bellman fixed point and stationary drift inequality.}
Fix $\beta\in(0,1)$ (chosen explicitly in Step~3) and define
$T_\beta:\mathbb{R}^{\mathcal{S}_w}\to\mathbb{R}^{\mathcal{S}_w}$ by
\[
  (T_\beta V)(s)
  :=\max_{\alpha\in\{\mv{down},\mv{right}\}}
    \Bigl(\frac{r_\alpha(s)}{2}+\frac{\beta}{2}\bigl(V(\delta_\alpha(s,0))+V(\delta_\alpha(s,1))\bigr)\Bigr)
  \qquad(s\in\mathcal{S}_w).
\]
Starting from $V^{(0)}\equiv0$, set $V^{(m+1)}:=T_\beta V^{(m)}$ for $m\ge0$. Because $T_\beta$
is coordinatewise nondecreasing and $r_\alpha(s)\in\bits$, induction on $m$ gives
$0\le V^{(m)}(s)\le V^{(m+1)}(s)\le\frac{1}{2(1-\beta)}$ for all $m\ge0$ and
$s\in\mathcal{S}_w$ (if $V^{(m)}\le\frac{1}{2(1-\beta)}$ pointwise, then
$V^{(m+1)}(s)\le\frac12+\frac{\beta}{2(1-\beta)}=\frac{1}{2(1-\beta)}$). For each
$s\in\mathcal{S}_w$, the bounded nondecreasing sequence $\bigl(V^{(m)}(s)\bigr)_{m\ge0}$
therefore converges to a finite limit $V_\beta(s)\in\bigl[0,\frac{1}{2(1-\beta)}\bigr]$, and
continuity of $\max$ on $\mathbb{R}^2$ gives $V_\beta=T_\beta V_\beta$, i.e.,~\eqref{eq:bellman-disc}
holds for every $s\in\mathcal{S}_w$.

Since $\mathcal{S}_w$ is finite and nonempty, $V_\beta$ attains its minimum
$m_\beta:=\min_{z\in\mathcal{S}_w}V_\beta(z)=V_\beta(s_{\min})\ge0$ at some
$s_{\min}\in\mathcal{S}_w$. Put $g_\beta:=(1-\beta)m_\beta\ge0$ and
$h_\beta(s):=V_\beta(s)-m_\beta\ge0$. For each $s\in\mathcal{S}_w$, choose
$\alpha=\alpha_\beta(s)\in\{\mv{down},\mv{right}\}$ attaining the maximum
in~\eqref{eq:bellman-disc}, and write $s_b:=\delta_\alpha(s,b)$ for $b\in\bits$. Since
$V_\beta(s_b)\ge m_\beta$ and $1-\beta>0$, we have
$(1-\beta)\frac{V_\beta(s_0)+V_\beta(s_1)}{2}\ge(1-\beta)m_\beta=g_\beta$, so
\begin{align}
  \frac{r_\alpha(s)}{2}+\frac{h_\beta(s_0)+h_\beta(s_1)}{2}
  &=\frac{r_\alpha(s)}{2}+\frac{\beta}{2}\bigl(V_\beta(s_0)+V_\beta(s_1)\bigr) \nonumber\\
  &\qquad\quad{}+\frac{1-\beta}{2}\bigl(V_\beta(s_0)+V_\beta(s_1)\bigr)-m_\beta \nonumber\\
  &\ge V_\beta(s)+g_\beta-m_\beta \;=\; h_\beta(s)+g_\beta.\label{eq:undisc-step}
\end{align}

\emph{Step 2: Lower-bounding $g_\beta$ by alternating $w$-blocks from $s_{\min}$.}
Fix an integer $M\ge3$ and put $P:=2Mw$. Let $(\alpha_0,\dots,\alpha_{P-1})$ be the
deterministic schedule that alternates $w$ \mv{down} moves with $w$ \mv{right} moves for $M$
cycles: for each $k\in\{1,\dots,M\}$ (starting at $t_k:=2(k-1)w$) and $0\le i<w$, set
$\alpha_{t_k+i}:=\mv{down}$ and $\alpha_{t_k+w+i}:=\mv{right}$. Let $B_1,\dots,B_P$ be
independent uniform bits in $\bits$, and define $S_0:=s_{\min}$ and
$S_{t+1}:=\delta_{\alpha_t}(S_t,B_{t+1})$ for $0\le t<P$.

For each $0\le t<P$, equation~\eqref{eq:bellman-disc} at $S_t$ gives
$V_\beta(S_t)\ge\frac{r_{\alpha_t}(S_t)}{2}+\frac{\beta}{2}\bigl(V_\beta(\delta_{\alpha_t}(S_t,0))+V_\beta(\delta_{\alpha_t}(S_t,1))\bigr)$.
Because $S_t$ is a function of $(B_1,\dots,B_t)$ and $B_{t+1}$ is uniform on $\bits$ and
independent of $(B_1,\dots,B_t)$, taking expectations over $(B_1,\dots,B_P)$ yields
$\E[V_\beta(S_t)]\ge\E\bigl[r_{\alpha_t}(S_t)/2\bigr]+\beta\,\E[V_\beta(S_{t+1})]$.
Multiplying by $\beta^t$ and summing over $t=0,\dots,P-1$ telescopes to
\begin{align*}
  m_\beta=V_\beta(s_{\min})
  &\ge\sum_{t=0}^{P-1}\beta^t\,\E\Bigl[\frac{r_{\alpha_t}(S_t)}{2}\Bigr]+\beta^P\,\E[V_\beta(S_P)]\\
  &\ge\beta^P\,\E\Bigl[\sum_{t=0}^{P-1}\frac{r_{\alpha_t}(S_t)}{2}\Bigr]+\beta^P m_\beta,
\end{align*}
using $r_{\alpha_t}(S_t)\ge0$, $\beta^t\ge\beta^P$, and $V_\beta(S_P)\ge m_\beta$.

For each bit sequence $(B_1,\dots,B_P)\in\bits^P$, write
$S_t=(x^{(t)},y^{(t)},d^{v,(t)},d^{h,(t)})$ and define integer counters
$(c_v^{(t)},c_h^{(t)})$ by setting $c_v^{(0)}:=s_h(S_0)$, $c_h^{(0)}:=s_v(S_0)$, and
\[
  (c_v^{(t+1)},c_h^{(t+1)}):=
  \begin{cases}
    (c_v^{(t)}+d^{v,(t)}_1,\;c_h^{(t)}) & \text{if }\alpha_t=\mv{down},\\
    (c_v^{(t)},\;c_h^{(t)}+d^{h,(t)}_1) & \text{if }\alpha_t=\mv{right}.
  \end{cases}
\]
At every step, $(c_v^{(t+1)}+c_h^{(t+1)})-(c_v^{(t)}+c_h^{(t)})=r_{\alpha_t}(S_t)$. Moreover,
using $\sum_{j=1}^w\rho(b,z,d)_j=\sum_{j=1}^w d_j+\kappa(b,z,d)$ (\cref{def:rowstep}) as in
\cref{thm:move-sound}, induction on $t$ gives
$c_v^{(t)}+s_v(S_t)=c_h^{(t)}+s_h(S_t)=:C^{(t)}$ for all $0\le t\le P$ (the swapped initial
values make both $c_v^{(0)}+s_v(S_0)=c_h^{(0)}+s_h(S_0)$ and $c_v^{(0)}+c_h^{(0)}=C^{(0)}$
equal $s_v(S_0)+s_h(S_0)$, even when $S_0$ is unbalanced).

Fix a cycle $k\in\{1,\dots,M\}$, put $t:=t_k$, and write
$\xi^{(k)}=\xi_1\cdots\xi_w:=B_{t+1}\cdots B_{t+w}$ and
$\eta^{(k)}=\eta_1\cdots\eta_w:=B_{t+w+1}\cdots B_{t+2w}$:
\begin{itemize}[leftmargin=2em]
\item Write $d^{v,(t)}=e_1\cdots e_w$. Over the $w$ \mv{down} moves at steps
$t,\dots,t+w-1$ (\cref{def:moves}), induction on $i\in\{0,\dots,w\}$ shows that $x^{(t+i)}$
ends with $\xi_1\cdots\xi_i$, $d^{v,(t+i)}$ begins with $e_{i+1}\cdots e_w$, and
$c_v^{(t+i)}=c_v^{(t)}+\sum_{r=1}^i e_r$. At $i=w$, we have $x^{(t+w)}=\xi^{(k)}$ and
$c_v^{(t+w)}=c_v^{(t)}+s_v(S_t)=C^{(t)}$.
\item Over the $w$ \mv{right} moves at steps $t+w,\dots,t+2w-1$, both
$x^{(t+w+j)}=\xi^{(k)}$ and $c_v^{(t+w+j)}=C^{(t)}$ stay unchanged for $0\le j\le w$, while
$d^{v,(t+w+j)}=\rho(\eta_j,\xi^{(k)},d^{v,(t+w+j-1)})$ for $1\le j\le w$. Define
$G(i,j):=C^{(t)}+\sum_{r=1}^i d^{v,(t+w+j)}_r$ for $0\le i,j\le w$. Then $G(0,j)=C^{(t)}$,
$G(i,0)\ge C^{(t)}$, and, by \cref{def:rowstep},
$G(i,j)=\max\bigl(G(i-1,j),G(i,j-1),G(i-1,j-1)+\ind{\xi_i=\eta_j}\bigr)$ for $1\le i,j\le w$.
By \cref{lem:lcs-basic}(a) (for $ij=0$), \cref{lem:lcs-basic}(d) (for $i,j\ge1$), and
induction on $i+j$,
$G(i,j)\ge C^{(t)}+\lcs(\pre{\xi^{(k)}}{i},\pre{\eta^{(k)}}{j})$ for all $0\le i,j\le w$; at
$(w,w)$ this gives
$C^{(t+2w)}=c_v^{(t+2w)}+s_v(S_{t+2w})=G(w,w)\ge C^{(t)}+\lcs(\xi^{(k)},\eta^{(k)})$.
\end{itemize}
Summing over $k=1,\dots,M$ yields $C^{(P)}-C^{(0)}\ge\sum_{k=1}^M\lcs(\xi^{(k)},\eta^{(k)})$.
Since $c_v^{(0)}+c_h^{(0)}=C^{(0)}\ge0$ and
$c_v^{(P)}+c_h^{(P)}=2C^{(P)}-s_v(S_P)-s_h(S_P)\ge 2C^{(P)}-2w$, we obtain
\begin{align*}
  \sum_{t=0}^{P-1}\frac{r_{\alpha_t}(S_t)}{2}
  =\frac{c_v^{(P)}+c_h^{(P)}-C^{(0)}}{2}
  &\ge\bigl(C^{(P)}-C^{(0)}\bigr)+\frac{C^{(0)}}{2}-w\\
  &\ge\sum_{k=1}^M\lcs\bigl(\xi^{(k)},\eta^{(k)}\bigr)-w.
\end{align*}
Each block pair $(\xi^{(k)},\eta^{(k)})$ is uniform on $\bits^w\times\bits^w$, so taking
expectations gives $\E\bigl[\sum_{t=0}^{P-1}r_{\alpha_t}(S_t)/2\bigr]\ge M\,\E[L_w]-w$. Since
$\lcs(0,0)=\lcs(1,1)=1$ and $\lcs(0,1)=\lcs(1,0)=0$ by \cref{lem:lcs-basic}(a),(d), we have
$\E[L_1]=1/2$, and \cref{lem:lcs-basic}(c) gives $\E[L_w]\ge w\,\E[L_1]=w/2$; hence
$M\,\E[L_w]-w\ge(M-2)w/2\ge w/2>0$ for $M\ge3$. Combining
$(1-\beta^P)m_\beta\ge\beta^P(M\,\E[L_w]-w)$ with
$0<1-\beta^P=(1-\beta)\sum_{j=0}^{P-1}\beta^j<(1-\beta)P$ (as $\beta\in(0,1)$ and $P=2Mw\ge6$)
yields
\begin{equation}\label{eq:gbeta-lb}
  g_\beta=(1-\beta)m_\beta
  \;\ge\;\frac{(1-\beta)\beta^P}{1-\beta^P}\bigl(M\,\E[L_w]-w\bigr)
  \;>\;\beta^{2Mw}\Bigl(\frac{\E[L_w]}{2w}-\frac{1}{2M}\Bigr).
\end{equation}

\emph{Step 3: Parameter choice and rounding to an integer certificate.}
Put $g_0:=\E[L_w]/(2w)\ge 1/4>0$ and $\varepsilon':=\min(\varepsilon,g_0)\in(0,g_0]$. Set
$M:=\max(3,\lceil 4/\varepsilon'\rceil)$, so $\frac{1}{2M}\le\frac{\varepsilon'}{8}$ and
$g_0-\frac{1}{2M}\ge g_0-\frac{\varepsilon'}{8}\ge\frac78 g_0>0$. Let
$\theta:=\frac{g_0-\varepsilon'/4}{g_0-\varepsilon'/8}\in(0,1)$ (as
$g_0-\varepsilon'/4\ge\frac34 g_0>0$) and set $\beta:=\theta^{1/(2Mw)}\in(0,1)$, so that
$\beta^{2Mw}=\theta$ and~\eqref{eq:gbeta-lb} gives
$g_\beta>\beta^{2Mw}(g_0-\varepsilon'/8)=g_0-\varepsilon'/4>0$.

Choose an integer $S>\max(8/\varepsilon',\,1/g_\beta)$ and define
$u(s):=\lfloor S\,h_\beta(s)\rfloor\ge0$ for $s\in\mathcal{S}_w$,
$R:=\lfloor S\,g_\beta\rfloor-1\ge0$ (as $S g_\beta>1$), and $K:=\max_{s\in\mathcal{S}_w}u(s)\ge0$.
Because $u(s)\le S h_\beta(s)$, $R\le S g_\beta-1$, and $S h_\beta(s_b)<u(s_b)+1$, multiplying
\eqref{eq:undisc-step} by $2S$ at $\alpha=\alpha_\beta(s)$ gives
\begin{align*}
  2\bigl(u(s)+R\bigr)
  &\le 2S\bigl(h_\beta(s)+g_\beta\bigr)-2\\
  &\le S\,r_\alpha(s)+S\,h_\beta(s_0)+S\,h_\beta(s_1)-2
  \;<\;S\,r_\alpha(s)+u(s_0)+u(s_1).
\end{align*}
Thus $(S,R,K,\mathcal{S}_w,u)$ satisfies \cref{def:cert}. Moreover, $R>S g_\beta-2$ and
$4/S<\varepsilon'/2$ give
\[
  \frac{2R}{S}\;>\;2g_\beta-\frac{4}{S}
  \;>\;2\Bigl(g_0-\frac{\varepsilon'}{4}\Bigr)-\frac{\varepsilon'}{2}
  \;=\;\frac{\E[L_w]}{w}-\varepsilon'\;\ge\;\frac{\E[L_w]}{w}-\varepsilon.
\]
Finally, every corner certificate obeys $2R/S\le\gamma$ (\cref{thm:corner-main}), while
$\E[L_w]/w\to\gamma$ as $w\to\infty$: for any $\eta>0$, pick $w\ge1$ with
$\E[L_w]/w\ge\gamma-\eta/2$ and take $\varepsilon=\eta/2$ above to get $2R/S\ge\gamma-\eta$.
Hence the supremum equals $\gamma$.
\end{proof}

\section{Sketch of the fourth-moment bridge}\label[appendix]{app:bridge}

This appendix sketches the proof of \cref{prop:rational-limit}. The complete argument is
the Lean development described in \cref{sec:lean}.

\begin{proof}[Proof sketch of \cref{prop:rational-limit}]
\emph{Fourth-moment concentration.}
Writing $\mu_{i,j}:=k^n\E[L_{i,j}]$, \cref{lem:rect} gives $2k^n \mu_{i,j}\le\mathrm{total}_k(n)$
whenever $i+j=n$. Since $L_{0,n}=L_{n,0}=0$, on each pair $(X,Y)\in\Sigma_k^n\times\Sigma_k^n$
the positive excess $\bigl(2k^{2n}D_{n,k}(X,Y)-\mathrm{total}_k(n)\bigr)_+$ is at most
$2k^n\max_{1\le i\le n-1}\bigl(k^n L_{i,n-i}(X,Y)-\mu_{i,n-i}\bigr)_+$. For each interior
split $1\le i\le n-1$, $L_{i,n-i}$ is $1$-Lipschitz in $n$ independent uniform letters, so an
integer Doob-martingale fourth-moment expansion over the $k^n$ active letter pairs (multiplied
by $k^n$ for the unused suffix letters) yields
$\sum_{X,Y\in\Sigma_k^n}(k^n L_{i,n-i}-\mu_{i,n-i})^4\le\tilde{c}_k n^2 k^{6n}$ with
$\tilde{c}_2=\tfrac{3}{16}$ and $\tilde{c}_k=4$ in general. Summing over the $n-1<n$ interior
splits and applying H\"older's inequality across the $k^{2n}$ pairs $(X,Y)$ bounds
$\bigl(\sum_{X,Y}(2k^{2n}D_{n,k}-\mathrm{total}_k(n))\bigr)^4=k^{8n}(2\,\mathrm{diagTotal}_k(n)-\mathrm{total}_k(n))^4$
by $(k^{2n})^3(2k^n)^4\cdot\tilde{c}_k n^3 k^{6n}=16\tilde{c}_k n^3 k^{16n}$; dividing by
$k^{8n}$ gives~\eqref{eq:rational-fourth} with $C_k=16\tilde{c}_k$ (\code{diagTotalK\_fourth\_bound}).

\emph{Amplification to all large $m$ (\code{asymptotic\_total\_lower\_of\_diag\_bound\_k}).}
Set $\tilde{R}=2R$ under the binary hypothesis and $\tilde{R}=R$ in general. Given
$p/q<\tilde{R}/S$, put $P'=2pS+1$ and $Q'=2qS$, so $P'S+1\le\tilde{R}Q'$. Choosing an even
block length $n$ large enough that the sublinear error $(C_k S^4 Q'^4 n^3)^{1/4}$ and constant
$C'Q'$ are absorbed by $(\tilde{R}Q'-P'S)n\ge n$ gives $P'\,k^{2n}n\le Q'\,\mathrm{total}_k(n)$.
Writing any $m\ge(2pS+1)n$ as $m=tn+r$ with $0\le r<n$ and $t\ge 2pS+1$, superadditivity
($t\,k^{2tn}\mathrm{total}_k(n)\le k^{2n}\mathrm{total}_k(tn)$) and monotonicity
($k^{2r}\mathrm{total}_k(tn)\le\mathrm{total}_k(tn+r)$) imply $p\,k^{2m}m\le q\,\mathrm{total}_k(m)$.
\end{proof}

\section{Certificate data and implementation statistics}\label[appendix]{app:data}

\Cref{tab:params} lists the parameters of every certificate reported in
\cref{tab:corner-results,tab:kary-results}, and \cref{tab:budget} breaks down the cost of
the largest computation.

\paragraph{Lean checks.}
In \code{CornerAutomaton/}, the files \code{Sound.lean} and \code{Fast.lean} have $812$
and $1{,}085$ lines. The width-$16$ certificate \code{C16} ($S=2^{24}$, $R=6{,}662{,}927$,
$K=97{,}128{,}899$) is partitioned into $2{,}704$ chunks of $2{,}048$ states, spread across
$68$ check modules and $169$ trie data modules, which amounts to $320$\,MB of generated Lean
source. Its full check completes in $63$\,min $36$\,s on $32$ cores. The contracted
certificate \code{E16} checks in $34.5$\,min on $32$ cores, which is $1.84$ times faster.

\paragraph{Verifiers.}
The two verifiers in \code{checker/} are short: \code{corner\_checker.cpp} has $586$
lines and \code{corner\_kary\_checker.cpp} has $416$. On $32$ threads,
\code{corner\_checker} verifies the five contracted certificates in times ranging from
$0.1$\,s at $W=16$ to $266.0$\,s at $W=24$. The $k$-ary solver \code{corner-kary} needs
$1.09$ bytes per state at $k=4$, $W=14$ for its per-bucket Elias--Fano arrays.

\begin{table}[!ht]\centering\footnotesize
\begin{tabular}{@{}rrlrrrr@{}}\toprule
$k$ & $W$ & Certificate & States & $S$ & $R$ & $K$\\\midrule
2 &  8 & single (\code{C8})  & 1{,}573 & $2^{20}$ & 407{,}233 & 2{,}929{,}321\\
2 &  8 & eager (\code{E8})   & 717 & $2^{20}$ & 407{,}234 & ---\\
2 & 12 & single (\code{C12}) & 96{,}819 & $2^{22}$ & 1{,}653{,}425 & 17{,}936{,}764\\
2 & 12 & eager (\code{E12})  & 41{,}590 & $2^{20}$ & 413{,}356 & ---\\
2 & 16 & eager (\code{E16})  & 2{,}343{,}562 & $2^{24}$ & 6{,}662{,}926 & ---\\
2 & 16 & single (\code{C16}) & 5{,}524{,}553 & $2^{24}$ & 6{,}662{,}927 & 97{,}128{,}899\\
2 & 16 & eager (\code{w16}) & 2{,}343{,}562 & $2^{30}$ & 426{,}427{,}300 & ---\\
2 & 18 & eager (\code{w18}) & 17{,}155{,}784 & $2^{30}$ & 427{,}482{,}178 & ---\\
2 & 20 & eager (\code{w20}) & 123{,}321{,}343 & $2^{30}$ & 428{,}328{,}928 & ---\\
2 & 22 & eager (\code{w22}) & 871{,}104{,}657 & $2^{30}$ & 429{,}023{,}482 & ---\\
2 & 24 & eager (\code{w24}) & 6{,}051{,}259{,}926 & $2^{30}$ & 429{,}603{,}489 & ---\\\midrule
3 & 10 & single & 130{,}350 & $2^{30}$ & 733{,}210{,}826 & 8{,}292{,}670{,}831\\
3 & 12 & single & 1{,}951{,}219 & $2^{30}$ & 738{,}592{,}185 & 10{,}120{,}451{,}548\\
3 & 14 & single & 28{,}694{,}563 & $2^{30}$ & 743{,}562{,}521 & 11{,}960{,}314{,}348\\
3 & 16 & single (\code{k3w8}) & 415{,}473{,}337 & $2^{30}$ & 746{,}843{,}079 & 13{,}837{,}144{,}994\\\midrule
4 & 10 & single & 435{,}473 & $2^{30}$ & 659{,}611{,}259 & 8{,}741{,}675{,}660\\
4 & 12 & single & 10{,}705{,}767 & $2^{30}$ & 666{,}701{,}647 & 10{,}658{,}547{,}634\\
4 & 14 & single (\code{k4w7}) & 260{,}436{,}573 & $2^{30}$ & 671{,}754{,}434 & 12{,}610{,}236{,}163\\\bottomrule
\end{tabular}
\caption{Parameters of the certificates in \cref{tab:corner-results,tab:kary-results}. The
certified bound is $2R/S$ for $k=2$ and $R/S$ for $k=3,4$ (\cref{sec:kary}). Eager
certificates carry no potential bound $K$ (\cref{lem:eager}).}\label{tab:params}
\end{table}

\begin{table}[!ht]\centering\small
\begin{tabular}{@{}lll@{}}\toprule
Component & Per state & Total\\\midrule
Elias--Fano state dictionary & $1.78$ bytes & $10.02$\,GiB\\
$24$-bit potentials & $3.00$ bytes & $16.91$\,GiB\\
Static arrays in total & $4.78$ bytes & \\
Peak RSS of the whole run & $5.15$ bytes & $29.04$\,GiB\\\midrule
Breadth-first search ($256$ partitions, $97$ levels) & & $2{,}965$\,s at $6.3$\,GiB peak RSS\\
Whole pipeline on $32$ cores & & $4.18$\,h ($15{,}064$\,s)\\
Certificate file written & & $27.35$\,GiB\\\bottomrule
\end{tabular}
\caption{Memory and time used by \code{corner-mem} for the width-$24$ certificate
($6{,}051{,}259{,}926$ states). The pipeline comprises BFS, indexing, solving,
certification, and writing the certificate.}\label{tab:budget}
\end{table}

\paragraph{Archived certificate files.}
The four certificate files archived on Zenodo~\cite{ZenodoCerts}, with their sizes and
SHA-256 digests, are:
\begin{itemize}[leftmargin=2em]
\item \code{w22.ecert} ($k=2$, $3.81$\,GiB, $R=429{,}023{,}482$):\\
{\footnotesize\texttt{053070b6d5dcd4ca56b09414185f37b993864843b86bb9f8ec176a6634c2ea8e}}
\item \code{w24.ecert} ($k=2$, $27.35$\,GiB, $R=429{,}603{,}489$):\\
{\footnotesize\texttt{16e42a929577f3078f8e44824e9aaaad0176c185af7641e28af975b0d784d4b2}}
\item \code{k3w8.kcert} ($k=3$, $2.71$\,GiB, $R=746{,}843{,}079$):\\
{\footnotesize\texttt{7f976c9195624b028495ee194f9235b2814cba871d2fd0d58861cb4ba5d6cdf7}}
\item \code{k4w7.kcert} ($k=4$, $1.70$\,GiB, $R=671{,}754{,}434$):\\
{\footnotesize\texttt{616f8e31b407427c88697e09847679faf4f98791ec24e459351e195474648688}}
\end{itemize}

\end{document}